%% file: main.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\input{macros}
\input{lean-status}

\pdftrailerid{}
\hypersetup{pdftitle={Limit laws for triangles, perfect matchings and spanning trees in random regular graphs},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Limit laws in random regular graphs]{Limit laws for triangles, perfect matchings\\ and spanning trees in random regular graphs}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $G(N,d)$ be a uniformly random $d$-regular graph on $N$ labelled vertices, $p=d/(N-1)$ and $d_*=\min(d,N-1-d)$. We prove that the number of triangles is asymptotically normal, with variance $(1+o(1))\binom N3(p(1-p))^3$, whenever $d_*\to\infty$. For even $N$ we prove that the number $Y$ of perfect matchings satisfies $(Y/\E Y-1)/\sigma_d\Rightarrow\mathcal N(0,1)$ with $\sigma_d^2=(1-p)^3/(6d^3)$, again whenever $d_*\to\infty$. This is the case of perfect matchings in a conjecture of Gao, with an explicit normalisation. We show that $\sigma_d\,\E Y$ is asymptotically the standard deviation for $d\ge4(N\log N)^{3/4}$; Gao proved this for $d=O(N^{1/7}/\log N)$. For spanning trees we prove asymptotic normality, with relative standard deviation $2\sigma_d$, when $d\ge N^{\kappa}$ for a fixed $\kappa>0$ and $d_*\to\infty$. Each count is, to first order, an affine function of the number of triangles. The main new tool is a bound for the mixed moments of the centred edge indicators in which every connected component of the set of edges gains its own power of $1/d_*$. \leanabstract{} The results on perfect matchings also use an expansion from an earlier preprint of the author and, for very small $d$, a theorem of Gao.
\end{abstract}

\maketitle

\input{sections/01-introduction}
\input{sections/02-moments}
\input{sections/03-triangles}
\input{sections/04-counts}
\input{sections/05-logarithms}
\input{sections/06-trees}
\input{sections/07-matchings}
\input{sections/08-codegree}
\input{sections/09-numerics}
\input{sections/10-questions}
\input{sections/11-verification}
\input{sections/declaration}

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}

%% file: macros.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{mainproposition}[maintheorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\J}{\mathbf{J}}                 % all-ones matrix
\newcommand{\pmk}{\mathfrak{m}}             % perfect matchings of K_N
\newcommand{\op}{\mathrm{op}}
\newcommand{\cG}{\bar G}                    % complement
\newcommand{\Trees}{\mathcal T}             % number of spanning trees
\newcommand{\normal}{\mathcal N(0,1)}
\newcommand{\good}{\mathcal G}
\newcommand{\s}{s}                          % component exponent
\newcommand{\Lm}{\Lambda^{\mathsf M}}       % matchings
\newcommand{\Lt}{\Lambda^{\mathsf T}}       % trees
\newcommand{\new}{\mathrm{new}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}
\DeclareMathOperator{\cyc}{cyc}

\newcommand{\OF}[1]{\cite[#1]{OF}}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}

%% file: lean-status.tex
\newcommand{\leanversion}{4.36.0}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\leanname{limit-laws-regular-graphs/lean}}
\newcommand{\leanabstract}{This bound and the theorem on triangles have been verified in Lean~4; the other results have not.}
\newcommand{\leanintro}{Proposition~\ref{prop:moments} and Theorem~\ref{thm:tri} have been formally verified in Lean~4. Theorems~\ref{thm:pm} and~\ref{thm:trees} and Proposition~\ref{prop:codegree} have not.}
\newcommand{\leanavailability}{The code is in the repository
\begin{center}\leanrepository{} (folder \leanfolder{}).\end{center}
The file to read is \leanname{Challenge.lean}: it imports only Mathlib and contains all the definitions and the five statements. The part written for this article has $17$ files with about $3600$ lines. The folder also contains unchanged copies of $15$ files of the development which accompanies \cite{OF}, so that it can be checked on its own.}
\newcommand{\leanaxioms}{The proofs contain no gap and no additional hypothesis; they use only the standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}.}
\newcommand{\leanaudit}{The five statements have been compared with the text by the AI agent that edited the present version, which did not write the Lean code; it found no discrepancy. A second AI agent, which did not write the code either, then compared them with the text and found no discrepancy. \emph{No human expert has reviewed them.} The whole development, including the files taken from \cite{OF}, has been compiled in a new folder, with a compiled version of Mathlib. A script has checked that the statements of \leanname{Challenge.lean} are those that are proved.}
\newcommand{\leandeclaration}{The formalization in Lean of Proposition~\ref{prop:moments} and Theorem~\ref{thm:tri} is also due to Claude Opus~5.6. Its statements have been compared with the text by AI agents only.}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{The questions}
Let $G(N,d)$ be a uniformly random $d$-regular simple graph with vertex set $[N]=\{1,\dots,N\}$, where $Nd$ is even. Fix a type of subgraph. How does the number of its copies in $G(N,d)$ fluctuate when $N\to\infty$ and $d=d(N)\to\infty$?

For the binomial random graph questions of this kind are classical. In a random regular graph the edges are dependent, the number of edges and the number of paths of length two are constant, and the fluctuations are smaller and of a different origin. Gao \cite[Conjecture~2]{GaoPM} conjectured that the numbers of perfect matchings, Hamilton cycles, spanning trees and $k$-factors ($k\le d-1$) are all asymptotically normal in $G(N,d)$ when $Nd$ is even and $\min(d,N-d)\to\infty$ (with $N$ even for perfect matchings and $kN$ even for $k$-factors). Conjecture~3 of the same paper says this about the number of $\ell$-cycles, for every $3\le\ell\le N$, and about the number of matchings with $\ell$ edges. Sah and Sawhney \cite[Section~1.1]{SS}, who determined the laws of small subgraph counts for dense degrees, announced as future work the treatment of ``all sparsities'', and asked whether the number of perfect matchings is asymptotically normal in dense random regular graphs.

We treat three cases: triangles, for all degrees; perfect matchings, for all degrees; and spanning trees, when $d$ is at least a power of $N$.

\subsection{Results}
Throughout, $d=d(N)$ and
\[
 D=N-1,\qquad p=\frac dD,\qquad q=1-p,\qquad d_*=\min(d,D-d),\qquad p_*=\min(p,q)=\frac{d_*}D .
\]
The condition $\min(d,N-d)\to\infty$ is the same as $d_*\to\infty$. All limits are for $N\to\infty$ along integers with $Nd$ even, and $\Rightarrow$ denotes convergence in law. Put
\[
 \tau_d^2=\binom N3(pq)^3,\qquad \sigma_d^2=\frac{q^3}{6d^3}.
\]
Let $X$ be the number of triangles of $G(N,d)$.

\begin{maintheorem}[Triangles]\label{thm:tri}
If $d_*\to\infty$, then
\[
 \E X=\binom N3p^3-\binom N2p^2q+O(d_*),\qquad \Var X=\bigl(1+O(1/d_*)\bigr)\tau_d^2,\qquad \frac{X-\E X}{\tau_d}\Rightarrow\normal ,
\]
and all moments of $(X-\E X)/\tau_d$ converge to those of $\normal$.
\end{maintheorem}

Here $N$ may be even or odd. Note that $\tau_d$ is of order $d_*^{3/2}$, so that the error term in the mean is negligible.

\begin{maintheorem}[Perfect matchings]\label{thm:pm}
Let $N$ be even, let $Y$ be the number of perfect matchings of $G(N,d)$, and let $d_*\to\infty$. Then
\begin{equation}\label{eq:pm}
 \frac1{\sigma_d}\Bigl(\frac Y{\E Y}-1\Bigr)\Rightarrow\normal
 \qquad\text{and}\qquad
 \frac1{\sigma_d}\Bigl(\frac Y{\E Y}-1\Bigr)+\frac{X-\E X}{\tau_d}\to0\ \text{ in probability.}
\end{equation}
If moreover $d=O(N^{1/7}/\log N)$ or $d\ge4(N\log N)^{3/4}$, then $\Var Y\sim\sigma_d^2(\E Y)^2$, and $(Y-\E Y)/\sqrt{\Var Y}\Rightarrow\normal$.
\end{maintheorem}

For $d=O(N^{1/7}/\log N)$ the limit law of $Y$ and its variance are due to Gao \cite[Theorems~1 and~10]{GaoPM}, and the second statement in \eqref{eq:pm} follows from the estimates of the same paper. We do not reprove these results, and we use them when $d<N^{1/200}$.

\begin{maintheorem}[Spanning trees]\label{thm:trees}
Let $\kappa>0$ be fixed, let $\Trees$ be the number of spanning trees of $G(N,d)$, and suppose that $d\ge N^\kappa$ and $d_*\to\infty$. Then
\[
 \frac1{2\sigma_d}\Bigl(\frac{\Trees}{\E\Trees}-1\Bigr)\Rightarrow\normal,\qquad \Var\Trees\sim4\sigma_d^2(\E\Trees)^2,
\]
and $\frac1{2\sigma_d}\bigl(\frac{\Trees}{\E\Trees}-1\bigr)+\frac{X-\E X}{\tau_d}\to0$ in $L^2$.
\end{maintheorem}

So both counts are, to first order, decreasing affine functions of the number of triangles, and for even $N$ one has $\Trees/\E\Trees-1\approx2(Y/\E Y-1)$.

\emph{The word ``normal'' in the conjecture.} The conjecture of \cite{GaoPM} does not specify a normalisation. Theorem~\ref{thm:pm} proves it for perfect matchings, in the whole range $\min(d,N-d)\to\infty$, in the sense that $(Y-a_N)/b_N\Rightarrow\normal$ for explicit $b_N=\sigma_d\,\E Y$ and $a_N=\E Y$. If one asks for $b_N=\sqrt{\Var Y}$, as in \cite[Theorem~1]{GaoPM}, we have a proof only outside the window $N^{1/7}/\log N\ll d<4(N\log N)^{3/4}$. Inside the window \eqref{eq:pm} only gives $\Var Y\ge(1-o(1))\sigma_d^2(\E Y)^2$; we cannot exclude that rare graphs with very many perfect matchings dominate the variance. For Hamilton cycles and $k$-factors with $k\ge2$ we prove nothing, and for spanning trees we need $d\ge N^\kappa$. So Conjecture~2 of \cite{GaoPM} as a whole remains open. In Conjecture~3 of \cite{GaoPM} the present paper settles the case $\ell=3$ of cycles.

\emph{The condition $N-d\to\infty$.} Gao remarks \cite[Remark~4]{GaoPM} that this condition is ``likely not necessary'' in the conjectures, for the following reason: when $N-d=o(N^{1/3})$ and $k=o(N^{1/3})$, the asymptotic number of $k$-factors of a $d$-regular graph $G$ does not depend on $G$. This is a statement to first order, and our results agree with it: if $N-1-d=\delta$ is fixed then $Y/\E Y\to1$. A limit law concerns the next order, where the relative fluctuations are of size $N^{-3}$, and there the situation is different. For fixed $\delta\ge2$, as $N\to\infty$,
\[
 X-\E X\Rightarrow-(P-\E P),\qquad N^3\Bigl(\frac Y{\E Y}-1\Bigr)\Rightarrow P-\E P,\qquad N^3\Bigl(\frac\Trees{\E\Trees}-1\Bigr)\Rightarrow2(P-\E P),
\]
where $P$ has the Poisson law with mean $(\delta-1)^3/6$ (Proposition~\ref{prop:codegree}). So for these three counts a normal limit requires $N-d\to\infty$.

\subsection{What was known}\label{ss:known}
Table~\ref{tab:known} lists the limit laws for $G(N,d)$ that we know of. We have read the relevant statements, but not checked the proofs, in the arXiv versions of \cite{GaoPM,GaoTri,SS,GKW,GIL,AH} and in \cite{MWW}. The results of \cite{Bol,Wor,GW,Jan95} are quoted from these papers, and \cite{Jan94} from \cite{GaoPM,SS}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l l l@{}}
\toprule
count & degrees & source\\
\midrule
triangles & $d$ fixed (Poisson) & \cite{Bol,Wor}\\
 & $d=o(N^{1/5})$ (close to Poisson) & \cite{MWW}\\
 & $d\to\infty$, $d=o(N^{2/7})$ & \cite{GW}\\
 & $d\to\infty$, $d=O(N^{1/2})$; variance for $d=o(N^{2/5})$ & \cite[Theorems~11 and~9]{GaoTri}\\
 & $\min(d,N-d)\ge N/\log N$, with the variance & \cite[Theorem~1.2]{SS}\\
\midrule
perfect matchings & $d$ fixed (not normal) & \cite{Jan95}\\
 & $d\to\infty$, $d=O(N^{1/7}/\log N)$, with the variance & \cite[Theorems~1 and~10]{GaoPM}\\
\midrule
spanning trees & $d$ fixed (not normal) & \cite{GKW} ($d=3$), \cite{GIL}\\
\bottomrule
\end{tabular}
\medskip
\caption{Earlier limit laws for triangles, perfect matchings and spanning trees in $G(N,d)$.}\label{tab:known}
\end{table}

For a $d$-regular graph $G$ with complement $\cG$ one has $X(G)+X(\cG)=\binom N3-\frac12Nd(D-d)$, which is an identity of Goodman type; so each line on triangles also gives a result for the complementary degree. Thus for triangles the normal law was missing when $N^{1/2}\ll\min(d,N-d)\ll N/\log N$, and the asymptotic variance was missing from about $N^{2/5}$ on. For perfect matchings the law was missing when $d\gg N^{1/7}/\log N$. For spanning trees we have found no limit law for $d\to\infty$. The theorem of \cite{SS} is more general than ours in the dense range: it treats every fixed connected graph which is not a star, and joint laws. For unions of random permutations, a different model, see \cite{DJPP}. For fixed $d$ the limit law of the number of $k$-factors was found recently in \cite{AH}. The corresponding questions for the random graph with $N$ vertices and a given number of edges were treated by Janson \cite{Jan94}.

To the best of our knowledge, based on searches made up to January 2027, the remaining cases of Theorems~\ref{thm:tri}, \ref{thm:pm} and~\ref{thm:trees} are new.

\subsection{The main tool}\label{ss:tool}
For an edge $e$ of $K_N$ let $a_e=\ind_{\{e\in G\}}-p$, and for a finite set $H$ of edges let $a_H=\prod_{e\in H}a_e$. Let $H_1,\dots,H_r$ be the connected components of $H$, each with at least one edge, and put
\[
 \s(H)=\sum_{i=1}^r\Bigl\lceil\frac{|H_i|}2\Bigr\rceil .
\]

\begin{mainproposition}[Centred moments]\label{prop:moments}
For every $k$ there is a constant $C$ such that for all $N$, all $1\le d\le N-2$ with $Nd$ even, and every set $H$ of at most $k$ edges of $K_N$,
\begin{equation}\label{eq:moment}
 |\E\,a_H|\le C\,p_*^{|H|}\,d_*^{-\s(H)} .
\end{equation}
\end{mainproposition}

If the edges were independent the left side would be zero. The two smallest cases can be computed from the fact that $\sum_ya_{xy}=0$ for every vertex $x$: for two edges $e\ne f$,
\begin{equation}\label{eq:two}
 \E[a_ea_f]=-\frac{pq}{N-2}\ \text{ if $e,f$ are adjacent},\qquad
 \E[a_ea_f]=\frac{2pq}{(N-2)(N-3)}\ \text{ if they are disjoint.}
\end{equation}
Up to constants these are $p_*^2d_*^{-1}$ and $p_*^2d_*^{-2}$, as in \eqref{eq:moment}: two disjoint edges are much closer to being uncorrelated than two adjacent ones. Proposition~\ref{prop:moments} expresses this for all bounded configurations and all degrees.

With the exponent $\lceil|H|/2\rceil$ in place of $\s(H)$, and for even $N$, the bound was proved in \OF{Proposition~5.1}. In the dense range $\min(d,N-d)\ge N/\log N$, bounds of a similar kind, proved by complex integration, are contained in \cite[Proposition~2.7]{SS}. The gain by components is what makes the method of moments work. Consider two disjoint triangles $T,T'$. There are about $N^6$ such pairs, and
\[
 N^6\,|\E a_{T\cup T'}|=
 \begin{cases}O(d_*^{3})&\text{from the exponent }\lceil 6/2\rceil=3,\\ O(d_*^{2})&\text{from the exponent }\lceil3/2\rceil+\lceil3/2\rceil=4.\end{cases}
\]
The variance $\tau_d^2$ is itself of order $d_*^3$. So the first estimate does not show that such pairs are negligible, for any $d$, and the second one does.

The proof of Proposition~\ref{prop:moments} is by exchanging edges. It is self-contained and uses no enumeration of graphs.

\subsection{Why everything depends on the triangles}\label{ss:why}
Let $S_\ell=\sum_Ca_C$, the sum over all cycles $C$ of length $\ell$ in $K_N$; write $S=S_3$. We explain why the logarithms of the three counts have the same leading fluctuation.

\emph{Triangles.} Expand the indicator of each triangle in the variables $a_e$. The terms with one edge add up to zero. The terms with two adjacent edges $xy$, $xz$ add up to a multiple of $\sum_ea_e^2$, because $\sum_ya_{xy}=0$; and $\sum_ea_e^2$ is constant, since $a_e$ takes two values and the number of edges is fixed. Hence
\[
 X=\text{constant}+S ,
\]
exactly. By Proposition~\ref{prop:moments}, in the expansion of $\E S^k$ the only terms of full order $d_*^{3k/2}$ are those where $k/2$ vertex-disjoint triangles are taken twice each. This is the moment of a normal law.

\emph{Spanning trees.} Let $A$ be the adjacency matrix and $V=A-p(\J-I)$, where $\J$ is the all-ones matrix. The entries of $V$ off the diagonal are the numbers $a_{xy}$, and the rows of $V$ sum to zero. The matrix-tree theorem takes the form
\[
 \Trees=\frac{(pN)^{N-1}}N\det(I-B),\qquad B=\frac V{pN}.
\]
So $\log\Trees=\text{constant}-\sum_{k\ge2}\frac1k\tr B^k$. The term $k=2$ is constant, the term $k=3$ is $-2(pN)^{-3}S$, and the term $k$ contains $-2(pN)^{-k}S_k$. A sum $S_k$ has standard deviation of order at most $d_*^{k/2}$, so that the fluctuation of the $k$th term is of relative order $d^{-k/2}$ for $p\le\frac12$. The triangles win. Their contribution has standard deviation $2(pN)^{-3}\tau_d\sim2\sigma_d$.

\emph{Perfect matchings.} There is no determinant, but there is an expansion of the same type: for $d\ge N^{1/200}$ and with overwhelming probability, $\log Y$ is, up to $O(N^{-4})$, a constant plus a bounded number of terms which are combinations of small patterns in $B$. This was proved in \cite{OF} by a cluster expansion that follows a method of Mira; see the references there. The coefficient of $S$ is now $-(pN)^{-3}$, and the other patterns are again smaller by a factor $d_*^{-1/2}$ at least.

What remains is to pass from the logarithm to the count itself, normalised by its mean. The mean could be dominated by rare graphs. For dense degrees the rare graphs are so rare that they do not matter. For spanning trees there is an upper bound valid for every graph. For perfect matchings of degree between $N^{1/200}$ and $N^{3/4+o(1)}$ we use an argument of \cite{OF}: a graph weighted by its number of perfect matchings is a graph of degree $d-1$ plus a random matching, and for a typical graph of degree $d-1$ most of these additions create nothing exceptional. The error obtained there, $O(d^{-3/2})$, is just of the order of $\sigma_d$; using fourth moments in place of second moments we improve it to $O(d^{-2})$.

The idea of approximating the number of perfect matchings by an affine function of the number of triangles is that of Gao's proof \cite{GaoPM}, which goes back to Janson's projection method. What is different here is the way in which the approximation is established.

\subsection{Organisation}
Section~\ref{sec:moments} proves Proposition~\ref{prop:moments} and a norm bound. Section~\ref{sec:triangles} proves Theorem~\ref{thm:tri}. Section~\ref{sec:counts} shows that centred pattern counts are affine in $S$ up to a small error, and Section~\ref{sec:logs} applies this to the expansions of $\log Y$ and $\log\Trees$. Theorem~\ref{thm:trees} is proved in Section~\ref{sec:trees} and Theorem~\ref{thm:pm} in Section~\ref{sec:matchings}. Up to this point only Theorem~\ref{thm:pm} uses results which are not proved here. Section~\ref{sec:codegree} treats bounded $N-1-d$, Section~\ref{sec:numerics} contains numerical illustrations, Section~\ref{sec:questions} open questions, and Section~\ref{sec:verification} says what has been verified, and how. \leanintro

\subsection{Conventions}
Expectations and probabilities refer to $G=G(N,d)$; when a second degree $l$ is involved we write $\E_l$, $\PP_l$. The letter $C$ denotes constants which may change from line to line and depend only on the fixed sizes of the patterns and the fixed parameters named in the statement, never on $N$ or $d$. We have $d/(pN)\le1$ and $p_*N\ge d_*$, and $p_*N\le2d_*$ for $N\ge2$. Complementation turns $G(N,d)$ into $G(N,D-d)$; it replaces $a_e$ by $-a_e$, exchanges $p$ and $q$, and leaves $p_*$, $d_*$ and $\tau_d$ unchanged.

%% file: sections/02-moments.tex
\section{Centred moments, component by component}\label{sec:moments}

In this section we prove Proposition~\ref{prop:moments}. The plan is that of \OF{Section~5}, where the weaker exponent $\lceil|H|/2\rceil$ is obtained for even $N$. We give all the details, since the exponent $\s(H)$ has to be followed through each step, and since $N$ may be odd here. (The parity of $N$ plays no role.)

By complementation we may assume $d\le D/2$ whenever convenient; then $p\le\frac12$, $p_*=p$, $d_*=d$. For bounded $N$ the proposition is trivial, with $C$ depending on the bound, because $p_*>0$. So $N$ may be assumed large in terms of $k$.

\subsection{A crude bound}
\begin{lemma}\label{lem:crude}
If $F$ is a set of at most $N/16$ edges, then $\PP(F\subset G)\le(8p)^{|F|}$ and $\E|a_F|\le(9p)^{|F|}$, for $1\le d\le D$.
\end{lemma}
\begin{proof}
If $d>N/8$ then $8p>1$ and there is nothing to prove. Let $d\le N/8$. Let $E$ be a set of edges, $uv\notin E$, and let $U$ be the set of ends of the edges of $E\cup\{uv\}$, with $|U|\le N/8$. Take a $d$-regular $G\supset E\cup\{uv\}$ and an ordered pair $(a,b)$ with $ab\in G$, $a\notin U\cup N_G(u)$ and $b\notin U\cup N_G(v)$. There are at least $Nd-2d(|U|+d)\ge Nd/2$ such pairs. Replacing $uv,ab$ by $ua,vb$ gives a $d$-regular graph $G'\supset E$. Given $G'$ we have $a\in N_{G'}(u)$ and $b\in N_{G'}(v)$, and $(G',a,b)$ determines $G$; so $G'$ arises at most $d^2$ times. Hence $\PP(E\cup\{uv\}\subset G)\le\frac{2d}N\PP(E\subset G)\le2p\,\PP(E\subset G)$. Induction gives the first claim. The second follows from $|a_e|\le\ind_{\{e\in G\}}+p$ by expanding the product.
\end{proof}

\subsection{The norm of the centred matrix}
Recall that $V=A-p(\J-I)$. Its rows sum to zero, and its entries off the diagonal are the $a_{xy}$.

\begin{lemma}\label{lem:hoeffding}
For $1\le d\le D$ and $x>0$, $\PP(\|V\|_{\op}>x)\le2\cdot9^NN^{N+2}\e^{-x^2/4}$.
\end{lemma}
\begin{proof}
Let $\mathbb P_0$ be the law of the random graph whose edges are present independently with probability $p$. Under $\mathbb P_0$ every $d$-regular graph has the same probability, so $G(N,d)$ is this random graph conditioned to be $d$-regular. The number $Nd/2=p\binom N2$ is an integer and is a mode of the number of edges, which has at most $\binom N2+1\le N^2$ values; hence $\mathbb P_0(e(G)=Nd/2)\ge N^{-2}$. Given $e(G)=Nd/2$ the graph is uniform, and there are at most $N^N$ degree sequences. We claim that the constant one is carried by the largest number of graphs. Let $(g_x)$ be a degree sequence with $g_u\ge g_v+2$. Fix all edges except those which join $u$ or $v$ to the set $W$ of vertices different from $u,v$ and adjacent to exactly one of them. The graphs with these data and the degrees $(g_x)$ correspond to the choices of the set of $k$ neighbours of $u$ in $W$, where $2k-|W|=g_u-g_v\ge2$. Passing to the degrees $g_u-1$, $g_v+1$ replaces $\binom{|W|}k$ by $\binom{|W|}{k-1}$, which is not smaller. Such moves lead from any sequence with sum $Nd$ to the constant one, and the claim follows. So $\mathbb P_0(G\text{ is $d$-regular})\ge N^{-N-2}$.

It remains to bound $\mathbb P_0(\|V\|_{\op}>x)$. A $\frac14$-net $\mathcal X$ of the unit sphere of $\mathbb R^N$ with at most $9^N$ points satisfies $\|V\|_{\op}\le2\max_{\xi\in\mathcal X}|\xi^{\T}V\xi|$. Here $\xi^{\T}V\xi=\sum_{u<v}2\xi_u\xi_va_{uv}$ and $\sum_{u<v}(2\xi_u\xi_v)^2\le2$, so Hoeffding's inequality gives $\mathbb P_0(|\xi^{\T}V\xi|>x/2)\le2\e^{-x^2/4}$.
\end{proof}

\subsection{New vertices and switchings}
Let $V_0\subset[N]$ and let $f$ be a function of $G$ which is unchanged by all relabellings of the vertices fixing $V_0$ pointwise. Let $x\in V_0$ and let $a,b\notin V_0$ be distinct. Then
\begin{align}
 (N-|V_0|)\,\E[f\,a_{xa}]&=-\sum_{y\in V_0\setminus\{x\}}\E[f\,a_{xy}],\label{eq:pend}\\
 (N-|V_0|)(N-|V_0|-1)\,\E[f\,a_{ab}]&=\sum_{\substack{x,y\in V_0\\x\ne y}}\E[f\,a_{xy}].\label{eq:free}
\end{align}
Indeed all vertices outside $V_0$ play the same role. So the left side of \eqref{eq:pend} is $\E[f\sum_{a\notin V_0}a_{xa}]$, and the row of $x$ sums to zero. For \eqref{eq:free} use in the same way $\sum_{a\ne b,\ a,b\notin V_0}a_{ab}=-\sum_{a\notin V_0,\,x\in V_0}a_{xa}=\sum_{x\ne y\in V_0}a_{xy}$.

Let $u,v,a,b$ be distinct vertices and let $\Psi$ be a function of the edges other than $uv,ab,ua,vb$. Exchanging $\{uv,ab\}$ with $\{ua,vb\}$ is a bijection between the $d$-regular graphs containing the first pair and not meeting the second and those containing the second and not meeting the first. With the indicators $x_1,x_2,x_3,x_4$ of $uv,ab,ua,vb$ this says
\[
 \E[\Psi\,x_1x_2(1-x_3)(1-x_4)]=\E[\Psi\,x_3x_4(1-x_1)(1-x_2)] .
\]
Put $\bar x_i=x_i-p$, that is $\bar x_1=a_{uv}$, $\bar x_2=a_{ab}$, $\bar x_3=a_{ua}$, $\bar x_4=a_{vb}$. Expanding,
\begin{equation}\label{eq:switch}
\begin{aligned}
 \E\Bigl[\Psi\bigl(&pq(\bar x_1+\bar x_2-\bar x_3-\bar x_4)+(q-p)(\bar x_1\bar x_2-\bar x_3\bar x_4)\\
 &+(\bar x_1+\bar x_2)\bar x_3\bar x_4-\bar x_1\bar x_2(\bar x_3+\bar x_4)\bigr)\Bigr]=0 .
\end{aligned}
\end{equation}

\subsection{How the exponent changes}
\begin{lemma}\label{lem:rules}
Let $H$ be a finite set of edges.
\begin{itemize}
\item[(i)] Removing one edge from $H$ lowers $\s$ by at most $1$.
\item[(ii)] Removing two edges of the same component of $H$ lowers $\s$ by at most $1$.
\item[(iii)] Adding an edge to $H$ does not lower $\s$.
\end{itemize}
\end{lemma}
\begin{proof}
If $m\in\{1,2\}$ edges are removed from a component with $h$ edges, the remaining pieces have $h-m$ edges in total. Since $\sum\lceil x_i\rceil\ge\lceil\sum x_i\rceil$, their contribution is at least $\lceil(h-m)/2\rceil\ge\lceil h/2\rceil-1$. For (iii), suppose that the new edge joins components with $h_1,h_2\ge0$ edges. Then $\lceil(h_1+h_2+1)/2\rceil\ge\lceil h_1/2\rceil+\lceil h_2/2\rceil$, as one sees by distinguishing parities. An edge with both ends in one component is clear.
\end{proof}

Removing two edges from \emph{different} components may lower $\s$ by $2$. This is the only bad case, and it will be seen to occur only where it is compensated by a factor $N^{-2}$.

\subsection{One step of the induction}
Fix the convention $1\le d\le D/2$. For an integer $r\ge0$ let $\mathsf S(r)$ be the statement:
\begin{quote}
for every $k$ there is $C$ such that $|\E a_H|\le Cp^{|H|}d^{-\min(\s(H),r)}$ for all $N$, all $1\le d\le D/2$ with $Nd$ even, and all sets $H$ of at most $k$ edges.
\end{quote}
Lemma~\ref{lem:crude} gives $\mathsf S(0)$. Since $\s(H)\le|H|$, Proposition~\ref{prop:moments} for $d\le D/2$, and hence for all $d$, follows if we show that $\mathsf S(r)$ implies $\mathsf S(r+1)$. Note that $\mathsf S(r)$ concerns sets of every bounded size; this is used below, where the sets grow.

\begin{lemma}\label{lem:rec}
Assume $\mathsf S(r)$. Let $H$ be a set of at most $k$ edges with $\s(H)\ge r+1$, let $uv\in H$, and let $a,b$ be two distinct vertices which are not ends of edges of $H$. Let $H'$ be obtained from $H$ by replacing $uv$ with the path $ua,ab,bv$. Then $\s(H')\ge\s(H)$ and
\[
 |\E a_H|\le\frac2p\,|\E a_{H'}|+C\,p^{|H|}d^{-r-1},
\]
where $C$ depends only on $k$, $r$ and the constants in $\mathsf S(r)$.
\end{lemma}
\begin{proof}
Replacing an edge by a path of length three keeps the component connected and adds two edges to it, so $\s(H')=\s(H)+1$. Let $H^-=H\setminus\{uv\}$ and $h=|H^-|=|H|-1$, and let $V_0$ be the set of ends of the edges of $H$. By Lemma~\ref{lem:rules}(i), $\s(H^-)\ge r$. Apply \eqref{eq:switch} with $\Psi=a_{H^-}$. Two of its terms are
\[
 pq\,\E[\Psi\bar x_1]=pq\,\E a_H,\qquad \E[\Psi\bar x_2\bar x_3\bar x_4]=\E a_{H'} .
\]
Since $pq\ge p/2$, it is enough to show that every other term is at most
\begin{equation}\label{eq:target}
 C\,p^{h+2}d^{-r-1}
\end{equation}
in absolute value. We have $N-|V_0|-1\ge D/2$ for large $N$, and $1/D=p/d$. So each use of \eqref{eq:pend} brings a factor $O(p/d)$, and each use of \eqref{eq:free} a factor $O(p^2/d^2)$. They turn the term into a bounded number of expectations $\E[a_Ka_e]$, where $K$ is a set of edges and $e$ is an edge that may or may not belong to $K$. If $e\in K$ we use
\begin{equation}\label{eq:square}
 \E[a_Ka_e]=(q-p)\,\E a_K+pq\,\E a_{K\setminus e},
\end{equation}
which follows from $a_e^2=(q-p)a_e+pq$.

(1) \emph{The term $pq\,\E[\Psi\bar x_2]$.} By \eqref{eq:free} it is $O(p\cdot p^2d^{-2})$ times a sum of terms $\E[a_{H^-}a_{xy}]$ with $x\neq y\in V_0$. If $xy\notin H^-$ such a term is $O(p^{h+1}d^{-r})$, by Lemma~\ref{lem:rules}(iii) and $\mathsf S(r)$. If $xy\in H^-$, the first part of \eqref{eq:square} is $O(p^hd^{-r})$. In the second part two edges of $H$, $uv$ and $xy$, have been removed, perhaps from different components, and $\s$ is at least $\s(H)-2\ge r-1$; so this part is $O(p\cdot p^{h-1}d^{-(r-1)})$. In total we get $O(p^{h+3}d^{-r-1})$. Here the loss of two units is compensated by the factor $d^{-2}$.

(2) \emph{The terms $pq\,\E[\Psi\bar x_3]$ and $pq\,\E[\Psi\bar x_4]$.} By \eqref{eq:pend} the first is $O(p\cdot pd^{-1})$ times a sum of terms $\E[a_{H^-}a_{uy}]$, $y\in V_0\setminus\{u\}$. If $uy\notin H^-$ (for instance if $y=v$, which gives $a_H$ back) the term is $O(p^{h+1}d^{-r})$. If $uy\in H^-$, the first part of \eqref{eq:square} is $O(p^hd^{-r})$. In the second part the set is $H\setminus\{uv,uy\}$. \emph{The two edges which have been removed share the vertex $u$, so they belong to the same component of $H$}, and by Lemma~\ref{lem:rules}(ii) $\s$ is at least $\s(H)-1\ge r$. So this part is $O(p\cdot p^{h-1}d^{-r})$. In total we get $O(p^{h+2}d^{-r-1})$. The other term is the same with $v$ in place of $u$.

(3) \emph{The term $\E[\Psi\bar x_1\bar x_2]=\E[a_Ha_{ab}]$.} By \eqref{eq:free} it is $O(p^2d^{-2})$ times a sum of terms $\E[a_Ha_{xy}]$. At most one edge of $H$ is removed, so these are $O(p^{h+1}d^{-r})$.

(4) \emph{The term $\E[\Psi\bar x_3\bar x_4]=\E[a_Ka_{vb}]$, with $K=H^-\cup\{ua\}$.} Apply \eqref{eq:pend} to the new vertex $b$ and the set $V_0\cup\{a\}$: we get $O(pd^{-1})$ times a sum of terms $\E[a_Ka_{vy}]$ with $y\in(V_0\cup\{a\})\setminus\{v\}$. If $vy\notin K$ the term is $O(p^{h+2}d^{-r})$. If $vy\in K$ then $vy\in H^-$; the first part of \eqref{eq:square} is $O(p^{h+1}d^{-r})$, and in the second part the set is $(H\setminus\{uv,vy\})\cup\{ua\}$. Again the two edges removed from $H$ share a vertex, now $v$, and Lemma~\ref{lem:rules}(ii),(iii) gives $\s\ge r$; this part is $O(p\cdot p^hd^{-r})$. In total $O(p^{h+2}d^{-r-1})$.

(5) \emph{The term $\E[\Psi\bar x_1\bar x_3\bar x_4]=\E[a_Ka_{vb}]$, with $K=H\cup\{ua\}$.} As in (4), but now at most one edge of $H$ is removed. The terms $\E[a_Ka_{vy}]$ are $O(p^{h+2}d^{-r})$, and the total is $O(p^{h+3}d^{-r-1})$.

(6) \emph{The terms $\E[\Psi\bar x_1\bar x_2\bar x_3]$ and $\E[\Psi\bar x_1\bar x_2\bar x_4]$.} The first is $\E[a_Ka_{ab}]$ with $K=H\cup\{ua\}$. Apply \eqref{eq:pend} to $b$, whose neighbour is $a$, and the set $V_0\cup\{a\}$: we get $O(pd^{-1})$ times a sum of terms $\E[a_Ka_{ay}]$, $y\in V_0$. The edge $ay$ belongs to $K$ only for $y=u$, and then \eqref{eq:square} leads to $a_K$ and $a_H$. So the terms are $O(p^{h+2}d^{-r})$, and the total is $O(p^{h+3}d^{-r-1})$. The other term is the same after exchanging $(u,a)$ and $(v,b)$.

All these bounds are at most \eqref{eq:target}.
\end{proof}

\subsection{End of the induction}
\begin{proof}[Proof of Proposition~\ref{prop:moments}]
Assume $\mathsf S(r)$ and let $H$ be a set of at most $k$ edges, with $\s(H)\ge r+1$ (otherwise there is nothing to prove). We apply Lemma~\ref{lem:rec} a number of times which is bounded in terms of $r$, always with new vertices $a,b$. This gives sets $H_0=H,H_1,H_2,\dots$ with $|H_i|=|H|+2i$ and $\s(H_i)\ge r+1$. By induction on $i$, and since $2p\le1$,
\begin{equation}\label{eq:iterate}
 |\E a_H|\le\Bigl(\frac2p\Bigr)^i|\E a_{H_i}|+C\sum_{m<i}\Bigl(\frac2p\Bigr)^mp^{|H|+2m}d^{-r-1}
 \le\Bigl(\frac2p\Bigr)^i|\E a_{H_i}|+Ci\,p^{|H|}d^{-r-1}.
\end{equation}

\emph{Case $Np^5\le1$.} Take $i=5$, with the edges chosen arbitrarily, and bound the last moment by $\mathsf S(r)$. Then $(2/p)^5\,p^{|H|+10}d^{-r}=32\,p^5\,p^{|H|}d^{-r}$, and $32p^5\le32/N\le32/d$.

\emph{Case $Np^5>1$.} Choose $uv\in H$ and put $H^-=H\setminus\{uv\}$. Apply the lemma repeatedly to the first edge of the path which has replaced $uv$. After $i=3r+5$ steps the set is $H_i=H^-\cup Q$, where $Q$ is a path from $u$ to $v$ with $\ell=6r+10$ internal vertices, none of which is an end of an edge of $H$. By \eqref{eq:iterate} and since $(2/p)^ip^{2i}\le1$, it is enough to show that
\begin{equation}\label{eq:end}
 |\E a_{H_i}|\le C\,p^{|H_i|}d^{-r-1}.
\end{equation}
Let $V_0$ be the set of ends of the edges of $H$. Take disjoint sets $U_1,\dots,U_\ell\subset[N]\setminus V_0$, each of size $t\ge N/(2\ell)$. By symmetry the moment does not depend on which vertices $v_m\in U_m$ are the internal vertices of the path. Summing over all choices,
\[
 t^\ell\,\E a_{H_i}=\E\Bigl[a_{H^-}\sum_{v_1\in U_1,\dots,v_\ell\in U_\ell}a_{uv_1}a_{v_1v_2}\cdots a_{v_\ell v}\Bigr].
\]
The sum is an entry of a product of $\ell+1$ submatrices of $V$. So it is at most $\|V\|_{\op}^{\ell+1}$ in absolute value; it is also at most $t^\ell$. Use the first bound if $\|V\|_{\op}\le N^{3/5}$ and the second one otherwise. With Lemma~\ref{lem:crude},
\[
 |\E a_{H_i}|\le(9p)^{|H^-|}\,N^{3(\ell+1)/5}\,t^{-\ell}+\PP\bigl(\|V\|_{\op}>N^{3/5}\bigr).
\]
By Lemma~\ref{lem:hoeffding} the last term is at most $\exp(-N^{6/5}/5)$ for large $N$, and this is negligible since $p$ and $1/d$ are at least $1/N$. In the first term $N^{3(\ell+1)/5}t^{-\ell}\le CN^{(3-2\ell)/5}$, while $p^{\ell+1}d^{-r-1}\ge N^{-(\ell+1)/5-(r+1)}$ because $p>N^{-1/5}$. The inequality $3-2\ell\le-(\ell+1)-5(r+1)$ holds as soon as $\ell\ge5r+9$, and $\ell=6r+10$. This proves \eqref{eq:end}, hence $\mathsf S(r+1)$.
\end{proof}

\subsection{Repeated edges}
In the applications an edge may occur several times in a product.
\begin{lemma}\label{lem:repeated}
Consider a product of at most $k$ factors $a_e$ in which $m$ distinct edges occur, and let $U$ be the set of those which occur exactly once. The expectation of the product is at most $Cp_*^md_*^{-\s(U)}$ in absolute value, with $C=C(k)$, for all $1\le d\le N-2$.
\end{lemma}
\begin{proof}
For $j\ge2$ we have $a_e^j=c_ja_e+c_j'$, where $c_j=q^j-(-p)^j$ and $c_j'=pq\bigl(q^{j-1}+(-1)^jp^{j-1}\bigr)$, because both sides agree for $a_e=q$ and $a_e=-p$. So $|c_j|\le1$ and $|c_j'|\le pq\le p_*$. Expand all the powers. In each resulting term the surviving edges form a set $H$ with $U\subset H$, and each of the $m-|H|$ missing edges has given a factor at most $p_*$. Now apply Proposition~\ref{prop:moments}, with $\s(H)\ge\s(U)$ by Lemma~\ref{lem:rules}(iii).
\end{proof}

\subsection{A norm bound for sparse degrees}
Lemma~\ref{lem:hoeffding} is useful only when $d$ is much larger than $(N\log N)^{1/2}$. For smaller powers of $N$ we use moments. Recall that $B=V/(pN)$.
\begin{lemma}\label{lem:norm}
Let $\kappa,c,K>0$ be fixed. Uniformly for $\frac12N^\kappa\le d\le N-2$,
\[
 \PP\bigl(\|B\|_{\op}>c\,d^{-1/3}\bigr)=O(N^{-K}).
\]
\end{lemma}
\begin{proof}
We show that $\E\tr V^{2k}\le C_kNd_*^k$ for every fixed $k$. Since $pN\ge d$, Markov's inequality then bounds the probability by $C_kNd_*^k(c\,d^{2/3})^{-2k}\le C'Nd^{-k/3}$, and $k$ is arbitrary. The trace is a sum over closed walks of length $2k$ in $K_N$. Let a walk have $v$ distinct vertices and $m$ distinct edges, $u$ of them used once; then $v\le m+1$ and $u+2(m-u)\le2k$. If $U$ is the set of edges used once then $\s(U)\ge u/2$, so Lemma~\ref{lem:repeated} bounds the term by $Cp_*^md_*^{-u/2}$. There are $O(N^v)$ walks of a given shape. So each shape contributes at most
\[
 CN^{m+1}p_*^md_*^{-u/2}\le C'N\,d_*^{m-u/2}\le C'Nd_*^k. \qedhere
\]
\end{proof}

%% file: sections/03-triangles.tex
\section{Triangles}\label{sec:triangles}

Let $S=\sum_Ta_T$, the sum over the $\binom N3$ triangles $T$ of $K_N$, where a triangle is regarded as a set of three edges.

\begin{lemma}\label{lem:XS}
For $1\le d\le N-2$ and every $d$-regular graph, $X=\binom N3p^3-\binom N2p^2q+S$.
\end{lemma}
\begin{proof}
Write $X=\sum_T\prod_{e\in T}(p+a_e)$ and expand. The terms with one factor $a_e$ give $p^2(N-2)\sum_ea_e=0$. Two adjacent edges lie in exactly one triangle, so the terms with two factors give $p$ times
\[
 \frac12\sum_x\Bigl[\Bigl(\sum_ya_{xy}\Bigr)^2-\sum_ya_{xy}^2\Bigr]=-\sum_ea_e^2=-\binom N2(pq^2+qp^2)=-\binom N2pq .\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:Smoments}
For every $k$ there is $C$ such that, for all $1\le d\le N-2$,
\[
 \bigl|\E S^k-\mu_k\tau_d^k\bigr|\le C\,d_*^{(3k-1)/2},
\]
where $\mu_k=(k-1)!!$ for even $k$ and $\mu_k=0$ for odd $k$. Moreover $\E S=O(d_*)$ and $\E S^2=\tau_d^2+O(d_*^2)$.
\end{proposition}
\begin{proof}
We have $\E S^k=\sum\E\bigl[a_{T_1}\cdots a_{T_k}\bigr]$, the sum over all ordered $k$-tuples of triangles. Let $\Gamma=T_1\cup\dots\cup T_k$ and let $\Gamma_1,\Gamma_2,\dots$ be its components. Let $\Gamma_c$ have $w_c$ vertices and $m_c$ edges, of which $u_c$ belong to exactly one $T_i$, and let $k_c$ be the number of indices $i$ with $T_i\subset\Gamma_c$. Counting edges with multiplicity, $3k_c\ge u_c+2(m_c-u_c)$, that is
\begin{equation}\label{eq:count1}
 m_c-\frac{u_c}2\le\frac{3k_c}2 .
\end{equation}
All degrees in $\Gamma$ are at least $2$, so $w_c\le m_c$. The set $U$ of edges which belong to exactly one $T_i$ meets $\Gamma_c$ in $u_c$ edges; edges in different components of $\Gamma$ are in different components of $U$; hence $\s(U)\ge\sum_c\lceil u_c/2\rceil$. By Lemma~\ref{lem:repeated} the tuples of a given isomorphism type contribute at most
\begin{equation}\label{eq:count2}
 C\prod_cN^{w_c}p_*^{m_c}d_*^{-\lceil u_c/2\rceil}\le C'\prod_cN^{w_c-m_c}\,d_*^{\,m_c-\lceil u_c/2\rceil}.
\end{equation}
By \eqref{eq:count1} the factor of $\Gamma_c$ is at most $d_*^{3k_c/2}$, and it is smaller by a factor $d_*^{-1/2}$ at least, except when
\[
 w_c=m_c,\qquad u_c\text{ is even},\qquad 3k_c=u_c+2(m_c-u_c).
\]
If $w_c=m_c$ then $\Gamma_c$ is connected with all degrees equal to $2$, so it is a cycle, and since it contains a triangle it is a triangle. Then $u_c=3$ if $k_c=1$, and $u_c=0$ if $k_c\ge2$. So the exceptional case is exactly the case where $\Gamma_c$ is a triangle and $k_c=2$. Consequently all types contribute $O(d_*^{(3k-1)/2})$ together, except the type where $k$ is even and $k/2$ vertex-disjoint triangles occur twice each.

There are $(k-1)!!$ ways of pairing the indices, and for each of them $(N)_{3k/2}6^{-k/2}=(1+O(1/N))\binom N3^{k/2}$ choices of the triangles. For such a tuple the product is $\prod a_e^2=\prod\bigl((q-p)a_e+pq\bigr)$, over $3k/2$ distinct edges. Expanding, and using Proposition~\ref{prop:moments} with $\s(J)\ge1$ for every nonempty set $J$ of edges, its mean is $(pq)^{3k/2}+O(p_*^{3k/2}d_*^{-1})$. Since $\binom N3p_*^3=O(d_*^3)$, this type contributes $(k-1)!!\,\tau_d^k+O(d_*^{3k/2-1})$, where we also used $1/N\le1/d_*$.

For $k=1$, \eqref{eq:count2} gives $\E S=O(d_*^{3-2})$. For $k=2$ the types other than two equal triangles are the following: two disjoint triangles, with a contribution $O(d_*^2)$; two triangles with one common vertex ($w=5$, $m=u=6$) or one common edge ($w=4$, $m=5$, $u=4$), both with a contribution $O(N^{-1}d_*^3)=O(d_*^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tri}]
Since $\frac12\le\max(p,q)\le1$, $\tau_d^2$ lies between two constant multiples of $d_*^3$. If $d_*\to\infty$, Proposition~\ref{prop:Smoments} gives $\E(S/\tau_d)^k\to\mu_k$ for every $k$. These are the moments of the standard normal law, which is determined by its moments, so $S/\tau_d\Rightarrow\normal$. Moreover $\E S/\tau_d=O(d_*^{-1/2})\to0$ and $\Var S=\E S^2-(\E S)^2=\tau_d^2+O(d_*^2)$. With Lemma~\ref{lem:XS} this gives all the assertions.
\end{proof}

For later use we note that, for all $1\le d\le N-2$,
\begin{equation}\label{eq:S4}
 \Var S\le Cd_*^3,\qquad \E(S-\E S)^4\le C\,d_*^6 .
\end{equation}

\begin{remark}\label{rem:odd}
The same proof works for the centred sums $S_\ell$ over the $\ell$-cycles of $K_N$ with $\ell$ odd and bounded. In a $k$-tuple of cycles of bounded odd lengths, a component of full order must again be a single cycle, and since its length is odd it has to occur exactly twice. So, if $d_*\to\infty$, the variables $S_\ell\bigl(N^\ell(pq)^\ell/2\ell\bigr)^{-1/2}$, $\ell=3,5,\dots,2m+1$, converge jointly to independent standard normal variables. For even $\ell$ a cycle which occurs once contributes to the full order $d_*^{\ell/2}$, and the mean of $S_\ell$ has to be subtracted first. This is not a statement on the number of $\ell$-cycles, whose expansion contains other patterns. We do not pursue this.
\end{remark}

%% file: sections/04-counts.tex
\section{Small patterns are affine functions of the triangle count}\label{sec:counts}

Let $K$ be a simple graph with vertex set $[v]$; isolated vertices are allowed. Let $|K|$ be the number of its edges and
\[
 S_K=\sum_\varphi a_{\varphi K},
\]
the sum over the injective maps $\varphi\colon[v]\to[N]$. If $K$ is a triangle then $S_K=6S$. We show that every $S_K$ is an affine function of $S$, up to an error whose variance is smaller, by a factor $d_*^{-1}$ at least, than what one would expect from the order of magnitude of $S$. The mechanism is simple. A pattern without leaves and with at least four edges has a small second moment; and a leaf can be removed exactly, because the rows of $V$ sum to zero.

Let $\cyc(K)=|K|-v+c(K)$ be the cyclomatic number, where $c(K)$ is the number of components (isolated vertices included). Define
\[
 \alpha(0)=-2,\quad \beta(0)=-1,\qquad \alpha(g)=g-1,\quad \beta(g)=0\quad(g\ge1).
\]
Both functions are nondecreasing and for all $g\ge0$
\begin{equation}\label{eq:ab}
 \alpha(g+1)\le\alpha(g)+2,\qquad \beta(g+1)\le\beta(g)+1 .
\end{equation}

\begin{lemma}\label{lem:affine}
For every $v$ there is $C$ such that the following holds for all $1\le d\le N-2$ and every simple graph $K$ on $[v]$, with $t=|K|$ and $g=\cyc(K)$. There are numbers $A_K,B_K$, depending only on $K$, $N$ and $d$, such that $S_K=A_K+B_KS+R_K$ with
\[
 \Var R_K\le C\,N^{2v+\alpha(g)}\,p_*^{2t}\,d_*^{-4},\qquad |B_K|\le C\,N^{v-3+\beta(g)}\,p_*^{t-3}.
\]
If $K$ has no vertex of degree one and is not the union of a triangle and isolated vertices, then one can take $B_K=0$.
\end{lemma}
\begin{proof}
Induction on $v$. Since $\alpha$ and $\beta$ are nondecreasing, the bounds for a graph with a smaller cyclomatic number imply those with $g$.

\emph{No vertex of degree one.} If $t=0$ then $S_K$ is constant. If $t=3$ then $K$ consists of a triangle and $v-3$ isolated vertices, so $S_K=6(N-3)_{v-3}S$, and $g=1$; the bound for $B_K$ holds. The values $t=1,2$ are impossible. Let $t\ge4$; then $g\ge1$. Take $A_K=B_K=0$ and expand $\E S_K^2$ over pairs $(\varphi,\psi)$. Suppose that $\varphi K$ and $\psi K$ have $\sigma$ common edges and that the images of $\varphi$ and $\psi$ have $w$ common vertices. Then there are $2t-\sigma$ distinct edges, and $2t-2\sigma$ of them occur once. By Lemma~\ref{lem:repeated}, and since $\s(U)\ge|U|/2$, such a pair contributes at most $Cp_*^{2t-\sigma}d_*^{-(t-\sigma)}$. There are $O(N^{2v-w})$ such pairs, and $p_*^{-\sigma}\le N^\sigma d_*^{-\sigma}$. So they contribute at most
\[
 C\,N^{2v-w}p_*^{2t-\sigma}d_*^{-(t-\sigma)}\le C\,N^{2v}p_*^{2t}\,N^{\sigma-w}d_*^{-t}.
\]
If $\sigma>0$, the common edges form a subgraph of $\varphi K$ with at most $w$ non-isolated vertices and cyclomatic number at most $g$, so $\sigma\le w-1+g$ and $\sigma-w\le\alpha(g)$. If $\sigma=0$ then $\sigma-w\le0\le\alpha(g)$. As $t\ge4$, this proves the bound for $\Var R_K\le\E S_K^2$.

\emph{A vertex $x$ of degree one}, with neighbour $u$. Put $K_0=K\setminus xu$, on the vertex set $[v]\setminus\{x\}$. Sum over the image of $x$ first. As the row of $\psi(u)$ sums to zero,
\[
 S_K=-\sum_{z\in[v]\setminus\{x,u\}}S^{(z)},\qquad S^{(z)}=\sum_{\psi\colon[v]\setminus\{x\}\to[N]}a_{\psi K_0}\,a_{\psi(u)\psi(z)},
\]
the last sum over injective $\psi$. (For $v=2$ the sum over $z$ is empty and $S_K=0$.)

If $uz\notin K_0$ then $S^{(z)}=S_{K_0\cup uz}$, a pattern with $v-1$ vertices, $t$ edges and cyclomatic number at most $g+1$. By induction the variance of its error term is at most $CN^{2v-2+\alpha(g+1)}p_*^{2t}d_*^{-4}$ and its coefficient is at most $CN^{v-4+\beta(g+1)}p_*^{t-3}$; by \eqref{eq:ab} this is what we need.

If $uz\in K_0$ then, by $a_e^2=(q-p)a_e+pq$, $S^{(z)}=(q-p)S_{K_0}+pq\,S_{K_0\setminus uz}$. These patterns have $v-1$ vertices, $t-1$ and $t-2$ edges, and cyclomatic number at most $g$. By induction, and since $pq\le p_*$, the variances of both error terms are at most
\[
 C\,N^{2v-2+\alpha(g)}p_*^{2t-2}d_*^{-4}=C\,N^{2v+\alpha(g)}p_*^{2t}d_*^{-4}\,(p_*N)^{-2},
\]
and the coefficients are at most $CN^{v-3+\beta(g)}p_*^{t-3}(p_*N)^{-1}$. Since $p_*N\ge d_*\ge1$, this is sufficient. There are at most $v-2$ values of $z$.
\end{proof}

The value $\alpha(0)=-2$ for forests, which has to be obtained by removing leaves, is important. With $\alpha(0)=0$ the next proposition would fail by a factor $N^2$, because of multigraphs which become trees when repeated edges are suppressed.

\medskip
From now on $F$ denotes a finite multigraph without loops, and
\[
 \homm(F,B)=\sum_{\varphi\colon V(F)\to[N]}\ \prod_{xy\in F}B_{\varphi(x)\varphi(y)},\qquad B=\frac V{pN},
\]
the sum over all maps, not only the injective ones. For instance, $\tr B^k=\homm(C_k,B)$, where $C_2$ is the double edge.

\begin{proposition}\label{prop:hom}
Let $F$ be a fixed multigraph without loops, with $i$ edges, $\chi$ components and all degrees at least $2$.
\begin{itemize}
\item[(i)] If $i\le3$ then $\homm(F,B)$ depends only on $N$ and $d$, except when $F$ is a triangle, and then $\homm(F,B)=6(pN)^{-3}S$.
\item[(ii)] Let $i\ge4$, and let $|c|\le C_0N^{1-\chi}$, where $c$ may depend on $N$ and $d$. Then, for $1\le d\le N-2$,
\[
 c\homm(F,B)=\mathrm{const}+\beta_FS+R_F,\qquad |\beta_F|\le C(pN)^{-4},\qquad \Var R_F\le C\Bigl(\frac{p_*}p\Bigr)^8d_*^{-4},
\]
where the constant and $\beta_F$ depend only on $F,c,N,d$, and $C$ depends only on $F$ and $C_0$.
\end{itemize}
\end{proposition}
\begin{proof}
(i) Every component has at least two edges, so $F$ is connected if $i\le3$. Counting degrees, $F$ has at most $i$ vertices. So $F$ is a double edge, a triple edge or a triangle. In the first two cases $\homm(F,B)=(pN)^{-i}\sum_{x\ne y}a_{xy}^i$, which is determined by the number of edges. For a triangle each triangle of $K_N$ is counted six times.

(ii) Split the sum over $\varphi$ according to which vertices of $F$ have equal images. Two vertices joined by an edge cannot be identified, as $V$ has zero diagonal. This expresses $\homm(F,V)$ as a sum, over finitely many quotient multigraphs $F'$ of $F$, of sums over injective maps. Let $F'$ have $v'$ vertices, $\chi'\le\chi$ components and $i$ edges, $m$ of which are distinct. Again all degrees are at least $2$. Reduce the powers as in the proof of Lemma~\ref{lem:repeated}. We get terms $S_K$, where $K$ is a simple graph on the vertex set of $F'$, contained in the simple graph underlying $F'$, with $t$ edges, and with coefficient $O(p_*^{m-t})$. Let $g=m-v'+\chi'$; this is the cyclomatic number of the underlying simple graph, so $\cyc(K)\le g$. Note that $v'\le m-g+\chi$.

By Lemma~\ref{lem:affine}, such a term contributes to $c\homm(F,B)$ a constant, a multiple of $S$ and an error term with variance at most
\[
 CN^{2-2\chi}(pN)^{-2i}\,p_*^{2(m-t)}\,N^{2v'+\alpha(g)}p_*^{2t}d_*^{-4}
 \le C\Bigl(\frac{p_*}p\Bigr)^{2i}(p_*N)^{-2(i-m)}\,N^{2-2g+\alpha(g)}\,d_*^{-4}.
\]
Here $2-2g+\alpha(g)$ is $0$ for $g=0$ and $1-g\le0$ for $g\ge1$. As $i\ge4$, $m\le i$ and $p_*N\ge1$, the bound for $\Var R_F$ follows.

The coefficient of $S$ is at most
\[
 CN^{1-\chi}(pN)^{-i}\,p_*^{m-t}\,N^{v'-3+\beta(g)}p_*^{t-3}\le C\,(pN)^{-i}(p_*N)^{m-3}\,N^{1-g+\beta(g)},
\]
and $1-g+\beta(g)\le0$ for all $g\ge0$. If $m=i$ then $F'$ is a simple graph with all degrees at least $2$ and with $i\ge4$ edges, no power has been reduced, $K=F'$, and $B_K=0$ by the last statement of Lemma~\ref{lem:affine}. If $m<i$, then $(p_*N)^{m-3}\le(pN)^{\max(m-3,0)}\le(pN)^{i-4}$, and the coefficient is $O((pN)^{-4})$.
\end{proof}

%% file: sections/05-logarithms.tex
\section{The expansions of the logarithms}\label{sec:logs}

We now introduce the two functions of $G$ which describe $\log\Trees$ and $\log Y$, and show that both are, up to small errors, affine functions of $S$.

\subsection{Spanning trees}
For a fixed integer $m\ge1$ put
\[
 \Lt_G=-\sum_{k=2}^{2m+1}\frac1k\tr B^k .
\]

\subsection{Perfect matchings: what is imported}\label{ss:imported}
Let $N$ be even and $\pmk=(N-1)!!$, the number of perfect matchings of $K_N$. Let $M$ be a uniform perfect matching of $K_N$, and for a $d$-regular graph $G$ put
\[
 W_G(t)=\E_M\prod_{xy\in M}\bigl(1+tN\,B_{xy}\bigr)=\sum_{k=0}^{N/2}W_kt^k .
\]
Since $1+NB_{xy}=1+a_{xy}/p=\ind_{\{xy\in G\}}/p$, we have $W_G(0)=1$ and
\begin{equation}\label{eq:W1}
 Y(G)=\pmk\,p^{N/2}\,W_G(1).
\end{equation}
Let $b=\lfloor N^{1/200}\rfloor$. We use three statements of \cite{OF}, in which $L$ is the fixed integer of the first one. They hold for all $d$-regular graphs, $b\le d\le N-1$, $N$ large, and concern single graphs, not random ones.
\begin{itemize}
\item[(M1)] \OF{Lemma~7.1}: if $\|B\|_{\op}\le2d^{-1/3}$ then $W_G(1)>0$ and
\[
 \log W_G(1)=\Lm_G+O(N^{-4}),\qquad\text{where}\qquad \Lm_G=\sum_{i=1}^L[t^i]\log W_G(t).
\]
\item[(M2)] \OF{Lemma~7.5}: $\Lm_G$ is a linear combination of finitely many terms $\homm(F,B)$, where the multigraphs $F$ do not depend on $N,d,G$, have no loops, have at most $L$ edges and have all degrees at least $2$. The coefficient of a term with $\chi$ components is $O(N^{1-\chi})$ and does not depend on $G$. The terms of $[t^i]\log W_G$ have exactly $i$ edges.
\item[(M3)] \OF{Lemma~7.6}: there are finitely many simple graphs $F_\iota$, $\iota\in I$, independent of $N,d,G$, such that $\Lm_G=c_0+\sum_\iota c_\iota\inj(F_\iota,G)$, where $\inj(F,G)$ is the number of injective maps $V(F)\to[N]$ which send edges to edges of $G$, and $c_0$, $c_\iota$ depend only on $N$ and $d$. If $F_\iota$ has $v$ vertices, $e$ edges and $\chi$ components, then $|c_\iota|\le CN^{1-\chi}d^{-e}$ and $v+1\le e+\chi$.
\end{itemize}
The positivity in (M1) is clear once one knows, as is proved there, that $W_G$ has no zero in a disc of radius larger than $1$, since $W_G$ is real on the real axis and $W_G(0)=1$.

\begin{lemma}\label{lem:W3}
The part of $\Lm_G$ which comes from multigraphs with at most three edges is $\mathrm{const}-c_N(pN)^{-3}S$, where $c_N=N^3/\bigl((N-1)(N-3)(N-5)\bigr)=1+O(1/N)$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:hom}(i) the multigraphs with two edges give constants. We have $W_1=0$, because the entries of $B$ sum to zero, so $[t^3]\log W_G=W_3$. Three given disjoint edges lie in a uniform perfect matching of $K_N$ with probability $1/\bigl((N-1)(N-3)(N-5)\bigr)$, so
\[
 W_3=\frac{N^3}{2^3\,3!\,(N-1)(N-3)(N-5)}\sum B_{x_1x_2}B_{x_3x_4}B_{x_5x_6},
\]
the sum over all $6$-tuples of distinct vertices. Remove the condition of distinctness by M\"obius inversion on the lattice of partitions of the six positions: a partition has the factor $\prod(-1)^{|P|-1}(|P|-1)!$ over its blocks $P$. Quotients with a loop or with a vertex of degree one give zero. What remains are partitions into two blocks, giving a triple edge and hence a constant, and partitions into three blocks of size two which give a triangle. The latter are the perfect matchings of the six positions which contain none of the pairs $\{1,2\},\{3,4\},\{5,6\}$; there are $8$ of them, and each has the factor $(-1)^3$. So they contribute $-8\homm(C_3,B)=-48(pN)^{-3}S$ to the sum, and $2^3\,3!=48$.
\end{proof}

\subsection{The leading term}
We write $\Lambda$ for $\Lm$ (then $\theta=1$ and $N$ is even) or for $\Lt$ (then $\theta=2$), and $\Delta=\Lambda_G-\E\Lambda_G$.

\begin{proposition}\label{prop:leading}
Uniformly for $1\le d\le N-2$ (and $d\ge b$ in the case of $\Lm$),
\[
 \Lambda_G=\mathrm{const}-\theta(pN)^{-3}\bigl(1+O(1/d)\bigr)S+R,\qquad \Var R\le C\Bigl(\frac{p_*}p\Bigr)^8d_*^{-4},
\]
where the constant and the factor of $S$ depend only on $N$ and $d$. Consequently $\Var\Lambda_G\le C\sigma_d^2$, and if $d_*\to\infty$ then
\[
 \frac{\Delta}{\theta\sigma_d}+\frac{X-\E X}{\tau_d}\to0\ \text{ in }L^2,\qquad \frac\Delta{\theta\sigma_d}\Rightarrow\normal,\qquad \Var\Lambda_G\sim\theta^2\sigma_d^2 .
\]
\end{proposition}
\begin{proof}
For $\Lt$ note that $\tr B^k=\homm(C_k,B)$. The term $k=2$ is constant, and the term $k=3$ is $-\frac13\cdot6(pN)^{-3}S$. The terms with $k\ge4$ are covered by Proposition~\ref{prop:hom}(ii); they change the coefficient of $S$ by $O((pN)^{-4})=O((pN)^{-3}d^{-1})$. For $\Lm$ use (M2), Lemma~\ref{lem:W3} and Proposition~\ref{prop:hom}(ii) in the same way.

Since $pN=d\,(1+O(1/N))$ and $\tau_d^2=\frac16N^3(pq)^3(1+O(1/N))$,
\begin{equation}\label{eq:scale}
 (pN)^{-3}\tau_d=\Bigl(\frac{q^3}{6(pN)^3}\Bigr)^{1/2}\bigl(1+O(1/N)\bigr)=\sigma_d\bigl(1+O(1/N)\bigr).
\end{equation}
We compare the error $R$ with $\sigma_d^2$. If $p\le\frac12$ then $q\ge\frac12$ and $\sigma_d^2\ge cd^{-3}$, while $\Var R\le Cd^{-4}$. If $p>\frac12$ then $p_*=q=d_*/D$, so that $\sigma_d^2\ge cq^3N^{-3}\ge c'q^6d_*^{-3}$, while $\Var R\le Cq^8d_*^{-4}$. Hence in all cases
\begin{equation}\label{eq:VarR}
 \Var R\le\frac{C}{d_*}\,\sigma_d^2 .
\end{equation}
With $\Var S\le Cd_*^3\le C'\tau_d^2$ we get $\Var\Lambda_G\le C\sigma_d^2$. Now let $d_*\to\infty$. Then
\[
 \frac\Delta{\theta\sigma_d}=-\bigl(1+O(1/d)\bigr)\frac{S-\E S}{\tau_d}+\frac{R-\E R}{\theta\sigma_d},
\]
the last term tends to zero in $L^2$, and $S-\E S=X-\E X$. Theorem~\ref{thm:tri} gives the rest.
\end{proof}

We also note the lower bound
\begin{equation}\label{eq:siglow}
 \sigma_d^2\ge\tfrac16N^{-6}\qquad(d_*\ge1),
\end{equation}
since $q\ge1/N$ and $d\le N$. So errors $O(N^{-4})$ in the logarithm are negligible compared with $\sigma_d$.

\subsection{From the logarithm to the count}
The next lemma isolates the passage from $\Delta$ to $\e^\Delta$. Its hypotheses say that an upper bound for the logarithm is available on a good event, and that the bad event is negligible in $L^2$.

\begin{lemma}\label{lem:transfer}
Let $s_N\to0$ be positive numbers. Let $\Delta_N$ be random variables with $\E\Delta_N=0$, $\Var\Delta_N\sim s_N^2$ and $\Delta_N/s_N\Rightarrow\normal$. Let $\Upsilon_N\ge0$ be random variables and $\good_N$ events, on the same probability spaces, such that for a constant $C_0$ and numbers $\eps_N=o(s_N)$
\[
 \Delta_N\le C_0\ \text{ and }\ |\log\Upsilon_N-\Delta_N|\le\eps_N\quad\text{on }\good_N,\qquad \E\bigl[(1+\Upsilon_N^2)\ind_{\good_N^{\mathsf c}}\bigr]=o(s_N^2).
\]
Then $\E(\Upsilon_N-1-\Delta_N)^2=o(s_N^2)$. Consequently $\E\Upsilon_N=1+o(s_N)$, $\Var\Upsilon_N\sim s_N^2$, and
\[
 \frac1{s_N}\Bigl(\frac{\Upsilon_N}{\E\Upsilon_N}-1\Bigr)-\frac{\Delta_N}{s_N}\to0\ \text{ in }L^2,
 \qquad \frac1{s_N}\Bigl(\frac{\Upsilon_N}{\E\Upsilon_N}-1\Bigr)\Rightarrow\normal .
\]
\end{lemma}
\begin{proof}
We omit the index $N$. The variables $(\Delta/s)^2$ are nonnegative, converge in law to the square of a standard normal variable, and their means converge to its mean $1$; hence they are uniformly integrable. For $x\le C_0$ we have $|\e^x-1-x|\le C\min(x^2,|x|)$. So on $\good$
\[
 |\Upsilon-1-\Delta|\le|\e^\Delta-1-\Delta|+\e^\Delta|\e^{\log\Upsilon-\Delta}-1|\le C\min(\Delta^2,|\Delta|)+C\eps .
\]
Here $\E\min(\Delta^2,|\Delta|)^2=s^2\,\E\bigl[(\Delta/s)^2\min(\Delta^2,1)\bigr]=o(s^2)$, by uniform integrability and because $\Delta\to0$ in probability. Off $\good$ we use $(\Upsilon-1-\Delta)^2\le3(\Upsilon^2+1+\Delta^2)$. Here $\E[\Delta^2\ind_{\good^{\mathsf c}}]=s^2\E[(\Delta/s)^2\ind_{\good^{\mathsf c}}]=o(s^2)$, again by uniform integrability, since $\PP(\good^{\mathsf c})\to0$. This proves the first claim. Let $\rho=\Upsilon-1-\Delta$. Then $\E\Upsilon=1+\E\rho=1+o(s)$ and $\Upsilon-\E\Upsilon=\Delta+\rho-\E\rho$, which gives the other claims.
\end{proof}

%% file: sections/06-trees.tex
\section{Spanning trees: proof of Theorem~\ref{thm:trees}}\label{sec:trees}

Let $\kappa>0$ be fixed, $d\ge N^\kappa$ and $d_*\to\infty$; $N$ may be even or odd. Fix an integer $m$ with $\kappa(2m+2)\ge15$, and let $\Lt$ be defined with this $m$.

\subsection{The determinant}
Let $d=\lambda_1\ge\lambda_2\ge\dots\ge\lambda_N$ be the eigenvalues of $A$. By the matrix-tree theorem $\Trees=\frac1N\prod_{i\ge2}(d-\lambda_i)$. On the orthogonal complement of the constant vector, $V=A+pI$; and $V$ vanishes on constants. Since $d+p=pN$,
\[
 d-\lambda_i=pN-(\lambda_i+p)=pN(1-\beta_i),\qquad \beta_i=\frac{\lambda_i+p}{pN},
\]
where $\beta_2,\dots,\beta_N$ and $0$ are the eigenvalues of $B$. Hence
\begin{equation}\label{eq:treedet}
 \Trees=\frac{(pN)^{N-1}}N\prod_{i=2}^N(1-\beta_i),\qquad -1\le\beta_i\le1 ,
\end{equation}
the bounds because $|\lambda_i|\le d$.

\subsection{An upper bound for every graph}
For $-1\le x\le1$,
\begin{equation}\label{eq:logineq}
 1-x\le\exp\Bigl(-\sum_{k=1}^{2m+1}\frac{x^k}k\Bigr).
\end{equation}
Indeed $\eta(x)=\log(1-x)+\sum_{k\le2m+1}x^k/k$ has the derivative $-x^{2m+1}/(1-x)$ on $(-1,1)$, which is positive for $x<0$ and negative for $x>0$; so $\eta\le\eta(0)=0$. Since $\tr B=0$, \eqref{eq:treedet} and \eqref{eq:logineq} give, for every $d$-regular graph,
\begin{equation}\label{eq:treeupper}
 \Trees\le\frac{(pN)^{N-1}}N\,\exp\Lt_G .
\end{equation}
If $\|B\|_{\op}\le d^{-1/3}$ then the terms of order larger than $2m+1$ in $\sum_i\log(1-\beta_i)$ add up to at most $CN\|B\|_{\op}^{2m+2}\le CN^{1-\kappa(2m+2)/3}\le CN^{-4}$, so that
\begin{equation}\label{eq:treeexp}
 \log\Trees=\log\frac{(pN)^{N-1}}N+\Lt_G+O(N^{-4}).
\end{equation}

\begin{lemma}\label{lem:treeonesided}
There is a constant $C$, depending only on $m$, such that $\Lt_G\le\E\Lt_G+C$ for every $d$-regular graph $G$ on $N$ vertices, for all large $N$ and $2\le d\le N-2$.
\end{lemma}
\begin{proof}
If $p\ge\frac12$ then $|B_{xy}|\le1/(pN)\le2/N$, so $|\tr B^k|\le2^k$ and $\Lt$ is bounded. Let $p<\frac12$. The matrices $V$ and $A+pI$ agree on the orthogonal complement of the constant vector; on that vector they are $0$ and $d+p=pN$. So, for $2\le k\le2m+1$,
\[
 (pN)^k\tr B^k=\tr(A+pI)^k-(pN)^k=\sum_{l=0}^k\binom klp^{k-l}\,\tr A^l-(pN)^k .
\]
Here $\tr A^l$ is the number of closed walks of length $l$ in $G$. Lift such a walk to the universal cover, which for every component of $G$ is the infinite $d$-regular tree. The number of walks whose lift is closed is $N\vartheta_l(d)$, where $\vartheta_l(d)$ is the number of closed walks of length $l$ from a given vertex of this tree. Let $n_l(G)\ge0$ be the number of the other closed walks. A walk counted by $n_l$ traverses the edges of a connected subgraph which contains a cycle. Such a subgraph has $e\le l$ edges and at most $e$ vertices, so by Lemma~\ref{lem:crude}
\[
 \E\,n_l(G)\le C\sum_{e\le l}N^e(8p)^e\le C'd^l .
\]
All the coefficients $\binom klp^{k-l}$ are nonnegative and $n_l(G)\ge0$. Therefore
\[
 (pN)^k\bigl(\tr B^k-\E\tr B^k\bigr)=\sum_{l}\binom klp^{k-l}\bigl(n_l(G)-\E n_l(G)\bigr)\ge-C\sum_{l\le k}d^l\ge-C'd^k ,
\]
and $\tr B^k\ge\E\tr B^k-C$. Multiply by $-1/k$ and sum over $k$.
\end{proof}

\subsection{Conclusion}
Let $\Delta=\Lt_G-\E\Lt_G$, let $\Upsilon=N(pN)^{-(N-1)}\e^{-\E\Lt_G}\,\Trees$, and let $\good$ be the event $\|B\|_{\op}\le d^{-1/3}$. We check the hypotheses of Lemma~\ref{lem:transfer} with $s_N=2\sigma_d$, which tends to zero. By Proposition~\ref{prop:leading}, $\Delta/2\sigma_d\Rightarrow\normal$ and $\Var\Delta\sim4\sigma_d^2$. By \eqref{eq:treeupper} and Lemma~\ref{lem:treeonesided}, $\Delta\le C$ and $0\le\Upsilon\le\e^C$ for every graph. On $\good$ we have $|\log\Upsilon-\Delta|\le CN^{-4}$ by \eqref{eq:treeexp}, and $N^{-4}=o(\sigma_d)$ by \eqref{eq:siglow}. Finally, by Lemma~\ref{lem:norm} with $K=7$,
\[
 \E\bigl[(1+\Upsilon^2)\ind_{\good^{\mathsf c}}\bigr]\le C\,\PP(\good^{\mathsf c})=O(N^{-7})=o(\sigma_d^2).
\]
Since $\Trees/\E\Trees=\Upsilon/\E\Upsilon$, Lemma~\ref{lem:transfer} gives the limit law and the variance, and together with the $L^2$ statement of Proposition~\ref{prop:leading} it gives the last assertion of Theorem~\ref{thm:trees}.\qed

%% file: sections/07-matchings.tex
\section{Perfect matchings: proof of Theorem~\ref{thm:pm}}\label{sec:matchings}

In this section $N$ is even, $b=\lfloor N^{1/200}\rfloor$, $\Lambda=\Lm$, $\Delta=\Lambda_G-\E\Lambda_G$, and $Y=Y(G)$. It suffices to show that every sequence of degrees with $d_*\to\infty$ has a subsequence along which the theorem holds. So we may assume that one of the following holds for all $N$:
\begin{center}
(dense) $d\ge4(N\log N)^{3/4}$;\qquad (middle) $b\le d<N/4$;\qquad (sparse) $d<b$.
\end{center}
The first two cases overlap. The variance has to be treated in the dense and in the sparse case, and for $b\le d=O(N^{1/7}/\log N)$, where we quote it from \cite{GaoPM}.

\subsection{Dense degrees}\label{ss:dense}
Call $G$ good if $\|V\|_{\op}\le d^{2/3}$. Then $\|B\|_{\op}\le d^{-1/3}$.

\begin{lemma}\label{lem:densebound}
Let $4(N\log N)^{3/4}\le d\le N-2$. There is a number $\lambda=\lambda(N,d)$ with $|\lambda|\le CN/d$ such that $|\Lambda_G-\lambda|\le C$ for every good graph. Moreover $|\Lambda_G|\le CN^L$ for every $d$-regular graph, $\PP(G\text{ not good})\le N^{-N/2}$ for large $N$, and $|\E\Lambda_G-\lambda|\le C$.
\end{lemma}
\begin{proof}
For $x\ne y$ we have $|B_{xy}|\le1/(pN)\le1/d$, and every row satisfies
\[
 \sum_y|B_{xy}|=\frac{dq+(D-d)p}{pN}=\frac{2dq}{pN}\le2 .
\]
Consider a term $c\homm(F,B)$ of (M2). First let $F$ be connected, with $v$ vertices and $i$ edges; $i\ge v$ because all degrees are at least $2$.

If $i\ge v+1$, choose a spanning tree of $F$, bound the entries of $B$ on the other $i-v+1\ge2$ edges by $1/d$, and sum over the vertices along the tree: $|\homm(F,B)|\le N2^{v-1}d^{-2}\le C$, because $d^2\ge N$.

If $i=v$ then $F$ is a cycle. For $v=2$, $\homm(F,B)=\tr B^2=\frac{qD}{pN}\le N/d$, which is independent of $G$. For $v\ge3$ and good $G$, $|\tr B^v|\le\|B\|_{\op}^{v-2}\tr B^2\le d^{-1/3}N/d\le1$, because $d^{4/3}\ge N$ for large $N$.

If $F$ has $\chi\ge1$ components then $|c|\le CN^{1-\chi}$. If all the components are double edges the term is independent of $G$, and at most $CN^{1-\chi}(N/d)^\chi\le CN/d$. Otherwise at least one component contributes a factor at most $C$, and each of the others a factor at most $CN/d$, so the term is at most $CN^{1-\chi}(N/d)^{\chi-1}\le C$ on good graphs. This proves the first claim. The second one follows from $|\homm(F,B)|\le N^{v}$, with $v\le L$.

By Lemma~\ref{lem:hoeffding}, a graph is not good with probability at most $2\cdot9^NN^{N+2}\exp(-d^{4/3}/4)$. Since $d^{4/3}/4\ge4^{1/3}N\log N$ and $4^{1/3}>1.58$, this is at most $N^{-N/2}$ for large $N$. With the crude bound this gives $|\E\Lambda_G-\lambda|\le C$.
\end{proof}

Let $4(N\log N)^{3/4}\le d$ and $d_*\to\infty$. Put
\[
 \Upsilon=\frac{Y}{\pmk\,p^{N/2}\,\e^{\E\Lambda_G}}=W_G(1)\,\e^{-\E\Lambda_G},
\]
and let $\good$ be the event that $G$ is good. We check the hypotheses of Lemma~\ref{lem:transfer} with $s_N=\sigma_d$. Those on $\Delta$ are in Proposition~\ref{prop:leading}. On $\good$, $|\Delta|\le C$ by Lemma~\ref{lem:densebound}, and $|\log\Upsilon-\Delta|\le CN^{-4}=o(\sigma_d)$ by (M1) and \eqref{eq:siglow}. Finally $Y\le\pmk$ for every graph, and $|\E\Lambda_G|\le CN/d+C\le CN$, so
\[
 \E\bigl[(1+\Upsilon^2)\ind_{\good^{\mathsf c}}\bigr]\le\bigl(1+p^{-N}\e^{CN}\bigr)N^{-N/2}\le\bigl(1+N^{N/4}\e^{CN}\bigr)N^{-N/2}=o(N^{-6}),
\]
where we used $p\ge d/N\ge N^{-1/4}$. Since $Y/\E Y=\Upsilon/\E\Upsilon$, Lemma~\ref{lem:transfer} and Proposition~\ref{prop:leading} prove all the assertions of Theorem~\ref{thm:pm} in the dense case; the second part of \eqref{eq:pm} holds even in $L^2$. In particular
\begin{equation}\label{eq:densevar}
 \frac{\E Y^2}{(\E Y)^2}\to1\qquad\text{if }d\ge4(N\log N)^{3/4}\text{ and }d_*\to\infty .
\end{equation}

\subsection{Middle degrees: the mean}
Let $b\le d<N/4$. Here $q\ge\frac34$, $d_*=d$, $p_*=p$ and $\sigma_d\ge cd^{-3/2}$. Put
\[
 \alpha=\frac{\E Y}{\pmk\,p^{N/2}\,\e^{\E\Lambda_G}},\qquad \zeta=\frac Y{\E Y}.
\]
If $\|B\|_{\op}\le2d^{-1/3}$, then by \eqref{eq:W1} and (M1)
\begin{equation}\label{eq:zeta}
 \log\zeta=\Delta-\log\alpha+O(N^{-4}).
\end{equation}
By Lemma~\ref{lem:norm} this holds with probability $1-O(N^{-K})$ for every fixed $K$. Everything now depends on the number $\alpha$.

\begin{proposition}\label{prop:alpha}
Uniformly for $b\le d<N/4$, $\ \log\alpha=O(d^{-2}+N^{-4})$.
\end{proposition}

In \OF{Section~9} the bound $\log\alpha\le C(d^{-3/2}+N^{-2})$ is proved, which is not sufficient here because $\sigma_d$ is of order $d^{-3/2}$. We repeat the argument with the necessary changes.

\begin{proof}[Proof of Proposition~\ref{prop:alpha}]
\emph{Lower bound.} Let $\good$ be the event $\|B\|_{\op}\le d^{-1/3}$, with $\PP(\good^{\mathsf c})=O(N^{-8})$. Since $\e^\Delta\ge1+\Delta$ and $\E\Delta=0$,
\[
 \alpha=\E\bigl[W_G(1)\e^{-\E\Lambda_G}\bigr]\ge(1-CN^{-4})\,\E\bigl[\e^\Delta\ind_\good\bigr]\ge(1-CN^{-4})\bigl(1-\PP(\good^{\mathsf c})-\E|\Delta|\ind_{\good^{\mathsf c}}\bigr).
\]
By the Cauchy--Schwarz inequality and $\Var\Lambda_G=O(1)$, the last expectation is $O(N^{-4})$. So $\alpha\ge1-O(N^{-4})$.

\emph{Upper bound: reduction to exceptional graphs.} Call $G$ \emph{exceptional} if $\|B\|_{\op}>2d^{-1/3}$ or $|\Delta|>1$, and let
\[
 \nu=\E[\zeta\ind_{\{G\text{ exceptional}\}}].
\]
If $G$ is not exceptional then, by (M1) and $\e^x\le1+x+x^2$ for $|x|\le1$,
\[
 Y\le\pmk\,p^{N/2}\e^{\E\Lambda_G+CN^{-4}}(1+\Delta+\Delta^2).
\]
As $1+x+x^2>0$ for all real $x$, we may take the mean of the right side over all graphs, and get $(1-\nu)\alpha\le\e^{CN^{-4}}(1+\Var\Lambda_G)$. Here $\Var\Lambda_G=O(d^{-3})$ by Proposition~\ref{prop:leading}. So, if $\nu\le\frac12$, $\log\alpha\le CN^{-4}+Cd^{-3}+2\nu$. It is enough to prove
\begin{equation}\label{eq:nu}
 \nu=O(d^{-2}+N^{-4}).
\end{equation}

\emph{A graph weighted by $Y$ is a graph of degree $d-1$ plus a matching.} The map $(G,M)\mapsto(G'=G\setminus M,M)$ is a bijection from the pairs formed by a $d$-regular graph $G$ and a perfect matching $M$ of $G$ to the pairs formed by a $(d-1)$-regular graph $G'$ and a perfect matching $M$ of its complement $\cG'$. Let $r(G')$ be the proportion of the perfect matchings $M$ of $\cG'$ for which $G'\cup M$ is exceptional. The graph $\cG'$ is uniform of degree $N-d>3N/4$. Hence
\[
 \nu=\frac{\E_{d-1}[Y(\cG')\,r(G')]}{\E_{d-1}Y(\cG')}\le\Bigl(\frac{\E_{N-d}Y^2}{(\E_{N-d}Y)^2}\Bigr)^{1/2}\bigl(\E_{d-1}r^2\bigr)^{1/2}\le\bigl(2\,\E_{d-1}r\bigr)^{1/2}
\]
for large $N$, by the Cauchy--Schwarz inequality, $0\le r\le1$ and \eqref{eq:densevar}. The latter applies, uniformly in $d$, since the degree $N-d$ is at least $3N/4$ and its co-degree $D-(N-d)=d-1$ is at least $b-1$, which tends to infinity. So \eqref{eq:nu} follows from
\begin{equation}\label{eq:r}
 \E_{d-1}r=O(d^{-4}+N^{-8}).
\end{equation}

\emph{When is $G=G'\cup M$ exceptional?} Quantities with a prime refer to $G'$ and the degree $d-1$; in particular $p'=(d-1)/D$. Let $\Pi$ be the adjacency matrix of $M$.

(a) \emph{Norm.} Off the diagonal $NB_{xy}=\ind_{\{xy\in G\}}/p-1$ and $p'/p=1-1/d$, so
\[
 NB=\Bigl(1-\frac1d\Bigr)NB'-\frac1d(\J-I)+\frac1p\Pi .
\]
If $\|B'\|_{\op}\le(d-1)^{-1/3}$ then $\|B\|_{\op}\le(1-\frac1d)(d-1)^{-1/3}+\frac2d\le2d^{-1/3}$, as $pN\ge d$. By Lemma~\ref{lem:norm} the contrary has probability $O(N^{-8})$ under $\PP_{d-1}$.

(b) \emph{Pattern counts.} With the notation of (M3) at the degree $d$, let $\new_\iota$ be the number of injective maps which embed $F_\iota$ into $G$ and use at least one edge of $M$. Then $\inj(F_\iota,G)=\inj(F_\iota,G')+\new_\iota$, and
\[
 \Delta=\Delta'+\omega+\sum_{\iota\in I}c_\iota\new_\iota,\qquad
 \begin{aligned}
 \Delta'&=\sum_\iota c_\iota\bigl(\inj(F_\iota,G')-\E_{d-1}\inj(F_\iota,\cdot)\bigr),\\
 \omega&=\sum_\iota c_\iota\bigl(\E_{d-1}-\E_d\bigr)\inj(F_\iota,\cdot).
 \end{aligned}
\]
For a fixed graph $F$ with $v$ vertices and $e$ edges, and a degree $l\le N/2$, expanding $\prod(l/D+a_f)$ and applying Proposition~\ref{prop:moments} (together with $\E a_f=0$) gives $\E_l\inj(F,\cdot)=(N)_v(l/D)^e(1+O(1/l))$. For $l=d-1$ and $l=d$ these numbers differ by $O(N^vp^e/d)$. By (M3), $|c_\iota|N^vp^e\le CN^{1-\chi+v-e}\le C$. So $\omega=O(1/d)$, and $|\omega|\le\frac13$ for large $N$. Consequently, $|\Delta|>1$ implies that $|\Delta'|>\frac13$ or that $|c_\iota|\new_\iota>1/(3|I|)$ for some $\iota$.

(c) \emph{New copies.} By \OF{Lemma~9.3}, for $F_\iota$ with $e$ edges and $\chi$ components and for $d<N/4$,
\[
 \E_{d-1}\E_M\,\new_\iota^4\le Cd^{4(e-1)}N^{4(\chi-1)},
\]
where $M$ is a uniform perfect matching of $\cG'$. As $|c_\iota|\le CN^{1-\chi}d^{-e}$, Markov's inequality shows that $|c_\iota|\new_\iota>1/(3|I|)$ has probability $O(d^{-4})$.

(d) \emph{The term $\Delta'$.} This is where more precision is needed than in \cite{OF}. Fix $\iota$, write $F=F_\iota$ and $c=c_\iota$, and let $g=\cyc(F)=e-v+\chi\ge1$. We have
\[
 \inj(F,G')=\sum_{K\subset F}p'^{\,e-|K|}S'_K,
\]
the sum over the spanning subgraphs $K$ of $F$, all regarded as graphs on $V(F)$; here $S_K'$ is the sum $S_K$ of Section~\ref{sec:counts} for $G'$. By Lemma~\ref{lem:affine} at the degree $d-1$, where $\cyc(K)\le g$, $\alpha(g)=g-1$ and $\beta(g)=0$,
\[
 c\,p'^{\,e-|K|}S_K'=\mathrm{const}+\beta'S'+R',
\]
where
\begin{align*}
 |\beta'|&\le CN^{1-\chi}d^{-e}p'^{\,e-|K|}N^{v-3}p'^{\,|K|-3}\le CN^{1-g}(p'N)^{-3}\le Cd^{-3},\\
 \Var_{d-1}R'&\le CN^{2-2\chi}d^{-2e}p'^{\,2e}N^{2v+g-1}(d-1)^{-4}\le CN^{1-g}d^{-4}\le Cd^{-4} .
\end{align*}
Summing over $K$ and $\iota$, $\Delta'=\beta''(S'-\E_{d-1}S')+R''$ with $|\beta''|\le Cd^{-3}$, $\E_{d-1}R''=0$ and $\E_{d-1}R''^2\le Cd^{-4}$. By Markov's inequality, with the fourth moment for the first term and the second moment for the other, and by \eqref{eq:S4},
\[
 \PP_{d-1}\bigl(|\Delta'|>\tfrac13\bigr)\le C\,d^{-12}\,\E_{d-1}(S'-\E S')^4+C\,d^{-4}\le Cd^{-12}d^6+Cd^{-4}=O(d^{-4}).
\]

Adding the bounds in (a), (c) and (d) gives \eqref{eq:r}. This proves the proposition.
\end{proof}

\subsection{Middle degrees: conclusion}
By \eqref{eq:zeta} and Proposition~\ref{prop:alpha}, $\log\zeta=\Delta+O(d^{-2}+N^{-4})$ with probability $1-o(1)$, and $d^{-2}+N^{-4}=o(\sigma_d)$ since $d\ge b\to\infty$. By Proposition~\ref{prop:leading}, $\Delta=O_{\PP}(\sigma_d)$, where $\sigma_d\to0$. Hence $\zeta-1=\Delta+o_{\PP}(\sigma_d)$, and \eqref{eq:pm} follows from Proposition~\ref{prop:leading}.

\subsection{Sparse degrees and the variance for \texorpdfstring{$d=O(N^{1/7}/\log N)$}{small d}}
Let $d\to\infty$ and $d=O(N^{1/7}/\log N)$; this includes the case $d<b$. Then $q\to1$ and $\sigma_d^2\sim1/(6d^3)$. Gao \cite[Theorem~10 and the formula following it]{GaoPM} proved that
\[
 \frac{\Var Y}{(\E Y)^2}=\frac1{6d^3}+O\Bigl(d^{-4}+\frac{d^3}N+\sqrt{\frac dN}\,\log^3N\Bigr),\qquad
 \frac{\Cov(X,Y)}{\E X\,\E Y}=-\frac1{d^3}+O\Bigl(d^{-4}+\frac dN\Bigr),
\]
and that $(Y-\E Y)/\sqrt{\Var Y}\Rightarrow\normal$ \cite[Theorem~1]{GaoPM}. (We follow the text of version~2 of \cite{GaoPM}; the abstract shown on the arXiv page has $\log^2N$ in place of $\log N$ in the range of $d$.) In our range the error terms are $o(d^{-3})$. Indeed, multiplied by $d^3$ they become $d^{-1}$, $d^6/N$ and, for the last one,
\[
 \Bigl(\frac{d^7\log^6N}N\Bigr)^{1/2}=O\bigl((\log N)^{-1/2}\bigr);
\]
for $d<N^{1/200}$ the last two are even smaller than a negative power of $N$. Similarly $d^3\cdot d/N\to0$. So $\Var Y\sim\sigma_d^2(\E Y)^2$. This gives the first part of \eqref{eq:pm} and the assertion on the variance. By Theorem~\ref{thm:tri}, $\E X\sim\Var X\sim d^3/6$. Hence the correlation coefficient of $X$ and $Y$ is
\[
 -\bigl(1+o(1)\bigr)\,\frac{d^{-3}\cdot d^3/6}{(d^3/6)^{1/2}\,(6d^3)^{-1/2}}=-1+o(1),
\]
and this gives the second part of \eqref{eq:pm}, in $L^2$. The proof of Theorem~\ref{thm:pm} is complete.\qed

\begin{remark}\label{rem:liminf}
In the window $N^{1/7}/\log N\ll d<4(N\log N)^{3/4}$ the limit law \eqref{eq:pm} implies, by Fatou's lemma, that $\liminf\Var Y/(\sigma_d\,\E Y)^2\ge1$. An upper bound would need some control of $\E[\zeta^2\ind_{\{G\text{ exceptional}\}}]$. The argument above controls only $\E[\zeta\ind_{\{G\text{ exceptional}\}}]$.
\end{remark}

%% file: sections/08-codegree.tex
\section{Bounded co-degree}\label{sec:codegree}

We now show that the condition $N-d\to\infty$ is necessary in Theorems~\ref{thm:tri}, \ref{thm:pm} and~\ref{thm:trees}. Let $\delta=N-1-d$ be fixed. The complement $\cG$ of $G$ is a uniform $\delta$-regular graph. Let $\bar X$ be its number of triangles, that is, the number of independent sets of size three in $G$; it has a Poisson limit. The ingredients are classical in this range, but we have not found a statement of the limit laws of the numbers of perfect matchings or of spanning trees.

If $\delta\in\{0,1\}$ then all $d$-regular graphs on $[N]$ are isomorphic, and $X$, $Y$ and $\Trees$ are constant. So let $\delta\ge2$.

\begin{proposition}\label{prop:codegree}
Let $\delta\ge2$ be fixed, $d=N-1-\delta$, and let $P$ have the Poisson law with mean $(\delta-1)^3/6$. Then, as $N\to\infty$ with $N\delta$ even,
\[
 X-\E X=-(\bar X-\E\bar X)\Rightarrow-(P-\E P),\qquad N^3\Bigl(\frac{\Trees}{\E\Trees}-1\Bigr)\Rightarrow2(P-\E P),
\]
and if $N$ runs through even numbers, $N^3\bigl(\frac Y{\E Y}-1\bigr)\Rightarrow P-\E P$. So none of $X$, $\Trees$ and $Y$ is asymptotically normal, for any normalisation by constants $a_N$ and $b_N>0$.
\end{proposition}
\begin{proof}
\emph{Triangles.} Passing to the complement changes the sign of every $a_e$, hence that of $S$. By Lemma~\ref{lem:XS} for $G$ and for $\cG$, $X-\E X=S-\E S=-(\bar X-\E\bar X)$. We have $\bar X\Rightarrow P$. For $\delta\ge3$ this is a theorem of Bollob\'as and of Wormald \cite{Bol,Wor}. For $\delta=2$ it is elementary: a $2$-regular graph is a union of cycles, so
\[
 \sum_N\frac{x^N}{N!}\sum_{\cG}u^{\bar X(\cG)}=\exp\Bigl(\sum_{k\ge3}\frac{x^k}{2k}+(u-1)\frac{x^3}6\Bigr)=\e^{(u-1)x^3/6}\,\frac{\e^{-x/2-x^2/4}}{\sqrt{1-x}}.
\]
The first factor is an entire function of $x$, and the second one has its only singularity at $x=1$. By singularity analysis, $\E u^{\bar X}\to\e^{(u-1)/6}$ for every $u\ge0$. Since $\E\bar X^2$ is bounded by Proposition~\ref{prop:Smoments}, $\E\bar X\to\E P$. This proves the first assertion.

\emph{Spanning trees and perfect matchings.} Let $\Lambda=\Lm$, $\theta=1$ or $\Lambda=\Lt$, $\theta=2$ as in Section~\ref{sec:logs}, where for $\Lt$ we take $\kappa=\frac12$. Here $p_*=q=\delta/D$ and $d_*=\delta$. Since $V=-(\bar A-q(\J-I))$, where $\bar A$ is the adjacency matrix of $\cG$, $V$ vanishes on constants and equals $-(\bar A+qI)$ on their orthogonal complement. So $\|B\|_{\op}\le(\delta+1)/(pN)$ for \emph{every} $G$, and every graph is good: by (M1), respectively \eqref{eq:treeexp}, the count is a number depending only on $N,d$ times $\exp(\Lambda_G+O(N^{-4}))$.

By Proposition~\ref{prop:leading}, $\Delta=-\theta N^{-3}(1+O(1/N))(S-\E S)+(R-\E R)$ with $\Var R=O(N^{-8})$. The variance of $S$ is bounded by \eqref{eq:S4}, and $S-\E S=-(\bar X-\E\bar X)$. Therefore
\[
 N^3\Delta=\theta(\bar X-\E\bar X)+o(1)\quad\text{in }L^2 .
\]
So $N^3\Delta\Rightarrow\theta(P-\E P)$.

Next, $\Lambda$ differs from a number $\lambda(N,d)$ by a bounded quantity: for $\Lm$ this is Lemma~\ref{lem:densebound}, and for $\Lt$ it is clear from $|\tr B^k|\le N\|B\|_{\op}^k\le C$. So $\Delta$ is bounded, and $\Upsilon=\exp(\Delta+O(N^{-4}))$ satisfies $\Upsilon=1+\Delta+O(\Delta^2+N^{-4})$. As $\E\Delta=0$ and $\E\Delta^2=O(N^{-6})$, we get $\E\Upsilon=1+O(N^{-4})$ and $N^3(\Upsilon/\E\Upsilon-1)=N^3\Delta+o_{\PP}(1)$. This proves the two limits. If $(Y-a_N)/b_N$ converged in law to a normal law, then by the convergence of types theorem $P$ would be normal or constant, which it is not; and similarly for $X$ and $\Trees$.
\end{proof}

In words: for $N-1-d$ fixed the counts $Y$ and $\Trees$ are constant to first order, in agreement, for $Y$, with \cite[Remark~4]{GaoPM}, and each is determined, up to a relative error $O(N^{-4})$ in mean square, by the number of triangles in the complement. In this approximation each such triangle multiplies the number of perfect matchings by $1+N^{-3}(1+o(1))$ and the number of spanning trees by $1+2N^{-3}(1+o(1))$.

%% file: sections/09-numerics.tex
\section{Numerical illustrations}\label{sec:numerics}

The following computations illustrate the results. They prove nothing, and the sizes are small.

\subsection{An exact check of the leading coefficients}
Let $N-1-d=2$, so that the complement is a union of cycles covering $[N]$. The number of perfect matchings is then given by inclusion and exclusion from the matching polynomials of cycles, and the number of spanning trees by the eigenvalues of cycles. Compare the complement $C_3\cup C_{N-3}$, and then $C_4\cup C_{N-4}$, with a Hamilton cycle $C_N$. By Section~\ref{sec:logs}, a triangle in the complement should add about $N^{-3}$ to $\log Y$ and $2N^{-3}$ to $\log\Trees$. A similar computation suggests $N^{-4}$ and $-2N^{-4}$ for a $4$-cycle. Table~\ref{tab:exact} agrees with this. It tests the coefficients of Lemma~\ref{lem:W3} and Proposition~\ref{prop:leading} for very dense graphs, and not the limit laws.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r r r r@{}}
\toprule
 & \multicolumn{2}{c}{$C_3\cup C_{N-3}$ against $C_N$} & \multicolumn{2}{c}{$C_4\cup C_{N-4}$ against $C_N$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$N$ & $N^3\,\partial\log Y$ & $N^3\,\partial\log\Trees$ & $N^4\,\partial\log Y$ & $N^4\,\partial\log\Trees$\\
\midrule
$24$ & $1.471$ & $2.613$ & $2.052$ & $-2.856$\\
$48$ & $1.210$ & $2.276$ & $1.414$ & $-2.376$\\
$96$ & $1.099$ & $2.131$ & $1.185$ & $-2.177$\\
$192$ & $1.048$ & $2.064$ & $1.088$ & $-2.086$\\
$384$ & $1.024$ & $2.032$ & $1.043$ & $-2.042$\\
\midrule
expected limit & $1$ & $2$ & $1$ & $-2$\\
\bottomrule
\end{tabular}
\medskip
\caption{Differences of logarithms, denoted by $\partial$, for two $(N-3)$-regular graphs whose complements differ by a short cycle. Exact counts for $Y$, high precision for $\Trees$.}\label{tab:exact}
\end{table}

\subsection{Triangles}
We simulated $G(N,d)$ by a Markov chain which exchanges pairs of edges, started from a circulant graph; between two recorded graphs the number of attempted exchanges was a small multiple of the number of edges. We have no bound for the distance of the samples from the uniform law, and successive samples are not exactly independent. Table~\ref{tab:sim1} shows the results. For $n$ independent normal samples the relative standard error of the variance would be $(2/n)^{1/2}$, that is $2\%$ for $5000$ samples and $6\%$ for $500$. When $d_*$ is about $20$ or larger the ratio $\Var X/\tau_d^2$ is close to $1$ within a few such errors; for $d_*=8$ it is about $0.73$, which shows how slowly the asymptotic regime is reached in $d_*$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
$N$ & $d$ & $d_*$ & samples & $\Var X/\tau_d^2$ & skewness & excess kurtosis\\
\midrule
$60$ & $12$ & $12$ & $6000$ & $0.971$ & $0.042$ & $0.037$\\
$101$ & $30$ & $30$ & $4000$ & $0.978$ & $0.041$ & $0.039$\\
$120$ & $20$ & $20$ & $5000$ & $0.952$ & $-0.019$ & $-0.064$\\
$120$ & $100$ & $19$ & $2500$ & $0.946$ & $-0.055$ & $-0.095$\\
$240$ & $40$ & $40$ & $2500$ & $0.987$ & $0.041$ & $-0.172$\\
$400$ & $60$ & $60$ & $1000$ & $0.974$ & $0.014$ & $-0.084$\\
\midrule
$100$ & $8$ & $8$ & $3000$ & $0.731$ & &\\
$100$ & $16$ & $16$ & $3000$ & $0.949$ & &\\
$100$ & $32$ & $32$ & $2500$ & $1.025$ & &\\
$100$ & $50$ & $49$ & $2000$ & $1.028$ & &\\
$100$ & $91$ & $8$ & $1500$ & $0.744$ & &\\
$200$ & $14$ & $14$ & $800$ & $0.880$ & &\\
$200$ & $60$ & $60$ & $500$ & $1.143$ & &\\
\bottomrule
\end{tabular}
\medskip
\caption{Simulated number of triangles. The two blocks come from two different programs; the second one did not record the higher moments.}\label{tab:sim1}
\end{table}

\subsection{Spanning trees and perfect matchings}
Table~\ref{tab:sim2} concerns the relation between the counts and $X$. The regression slope of $\log\Trees$ on $X$ is compared with the value $-2(pN)^{-3}$ of Proposition~\ref{prop:leading}. The part of $\Var\log\Trees$ which is not explained by a linear regression on $X$ should come mainly from the $4$-cycles. Their contribution to $\log\Trees$ is $-2(pN)^{-4}S_4$. If $\Var S_4\approx N^4(pq)^4/8$, as for independent edges, its variance is $\rho=3q/(4pN)$ times the leading term $4\sigma_d^2$, so that the unexplained part is about $\rho/(1+\rho)$. This is a heuristic prediction; \eqref{eq:VarR} only gives $O(1/d_*)$. It agrees with the simulations within about $10\%$ for $d\ge14$ (up to rounding for $d=91$), and less well for $d=8$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r r r r r@{}}
\toprule
 & & & & \multicolumn{2}{c}{unexplained part of $\Var\log\Trees$}\\
\cmidrule(l){5-6}
$N$ & $d$ & samples & slope$\big/\bigl(-2(pN)^{-3}\bigr)$ & observed & predicted\\
\midrule
$100$ & $8$ & $3000$ & $1.451$ & $0.102$ & $0.079$\\
$100$ & $16$ & $3000$ & $1.179$ & $0.040$ & $0.037$\\
$100$ & $32$ & $2500$ & $1.066$ & $0.016$ & $0.015$\\
$100$ & $50$ & $2000$ & $1.031$ & $0.007$ & $0.007$\\
$100$ & $91$ & $1500$ & $1.002$ & $0.001$ & $0.001$\\
$200$ & $14$ & $800$ & $1.235$ & $0.050$ & $0.047$\\
$200$ & $60$ & $500$ & $1.035$ & $0.008$ & $0.009$\\
\bottomrule
\end{tabular}
\medskip
\caption{Spanning trees: regression of $\log\Trees$ on the number of triangles.}\label{tab:sim2}
\end{table}

For perfect matchings exact counting limits us to about $N=24$. Table~\ref{tab:sim3} shows the correlation with $X$ and the ratio of the relative standard deviation to $\sigma_d$. The negative correlation is clear and becomes stronger when $d$ grows, but for such $N$ the corrections of relative order $1/d$ are large. In addition, along $d=N-5$ the regression slope of $\log Y$ on $X$, divided by $-(pN)^{-3}$, decreases from $1.88$ at $N=10$ to $1.11$ at $N=24$. This is compatible with the limit $1$, although here $d_*=4$ does not grow. \emph{These sizes are far too small to test the normality of $Y$}, and we do not claim that they do.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
 & & & \multicolumn{2}{c}{perfect matchings} & \multicolumn{2}{c}{spanning trees}\\
\cmidrule(lr){4-5}\cmidrule(lr){6-7}
$N$ & $d$ & samples & correlation & st.\ dev.$/\sigma_d$ & correlation & st.\ dev.$/2\sigma_d$\\
\midrule
$12$ & $5$ & $1500$ & $-0.728$ & $2.61$ & $-0.968$ & $1.33$\\
$12$ & $6$ & $1500$ & $-0.783$ & $1.85$ & $-0.979$ & $1.07$\\
$16$ & $5$ & $600$ & $-0.803$ & $2.02$ & $-0.945$ & $1.41$\\
$16$ & $8$ & $600$ & $-0.927$ & $1.52$ & $-0.980$ & $1.08$\\
$16$ & $11$ & $600$ & $-0.980$ & $0.99$ & $-0.993$ & $0.81$\\
$20$ & $8$ & $60$ & $-0.904$ & $1.21$ & $-0.967$ & $1.10$\\
$20$ & $14$ & $60$ & $-0.986$ & $0.92$ & $-0.994$ & $0.82$\\
\bottomrule
\end{tabular}
\medskip
\caption{Correlation of $Y$ and $\Trees$ with the number of triangles, and standard deviations of $Y/\E Y$ and $\Trees/\E\Trees$ in units of their asymptotic values. Exact counts on simulated graphs.}\label{tab:sim3}
\end{table}

%% file: sections/10-questions.tex
\section{What remains open}\label{sec:questions}

\emph{The variance of $Y$ in the intermediate window.} Is $\Var Y\sim\sigma_d^2(\E Y)^2$ for $N^{1/7}/\log N\ll d<4(N\log N)^{3/4}$? The lower bound holds (Remark~\ref{rem:liminf}). The exponent $3/4$ comes from the comparison of two quantities. The zero-free disc of \cite{OF} requires $\|V\|_{\op}\le2d^{2/3}$, up to a factor tending to $1$, and by Lemma~\ref{lem:hoeffding} the contrary has probability at most $\e^{-CN\log N}$ only when $d^{4/3}$ is at least a large multiple of $N\log N$. On the other hand, the bound $Y\le\pmk$ loses a factor of order $p^{-N/2}$, which has to be compensated. A better upper bound for $Y$ on graphs of large norm, or a zero-free disc under a weaker hypothesis, would enlarge the range.

\emph{Spanning trees for $d=N^{o(1)}$.} For $d\ge N^\kappa$ a bounded number of traces $\tr B^k$ is sufficient. For smaller degrees one needs about $\log N/\log d$ of them, and our constants are not uniform in the size of the patterns. For fixed $d$ the limit law is that of \cite{GIL}, an infinite product over Poisson variables. It seems plausible that Theorem~\ref{thm:trees} holds whenever $d_*\to\infty$.

\emph{Hamilton cycles and $k$-factors.} For these counts Conjecture~2 of \cite{GaoPM} is open for $d\to\infty$, as far as we know. The results of Sections~\ref{sec:moments} to~\ref{sec:counts} apply to any count whose logarithm can be expanded in patterns as in (M2), with an error $o(\sigma_d)$ outside a set of small probability. We do not have such an expansion for Hamilton cycles or for $k$-factors with $k\ge2$.

\emph{Cycles of other lengths.} For the number of $\ell$-cycles with fixed $\ell\ge4$, in the range of degrees between those of \cite{MWW,GW} and those of \cite{SS}, one has to expand the count in centred patterns, as in \cite{SS}, and to identify the leading ones. For even $\ell$ the means have to be treated as well. Proposition~\ref{prop:moments} seems to be the right tool, but we have not carried this out. Cycles whose length grows with $N$, which are included in Conjecture~3 of \cite{GaoPM}, are a different matter.

\emph{Rates of convergence.} The method of moments gives no useful rate here. Proposition~\ref{prop:Smoments} and \eqref{eq:VarR} suggest errors of relative order $d_*^{-1/2}$.

%% file: sections/11-verification.tex
\section{Verification}\label{sec:verification}

\subsection{What is verified}
Proposition~\ref{prop:moments} and Theorem~\ref{thm:tri} have been proved in Lean~4 with the library Mathlib (version \leanversion{} of both). \leanavailability{} In this file the random graph is uniform on the set of the $d$-regular graphs with vertex set $\{0,\dots,N-1\}$, and $p$, $p_*$, $d_*$, $a_e$ and $\s(H)$ are defined as here. The names of the statements are in the namespace \leanname{LimitLaws}, and the name of each proof is given in parentheses.
{\sloppy
\begin{itemize}
\raggedright
\item \leanname{CentredMoments} (\leanname{centredMoments}): Proposition~\ref{prop:moments}, for all $N$ and $1\le d\le N-2$ with $Nd$ even, with a constant that depends only on $k$.
\item \leanname{TriangleMean} (\leanname{triangleMean}) and \leanname{TriangleVariance} (\leanname{triangleVariance}): there is a constant $C$ such that
\[
 \Bigl|\E X-\binom N3p^3+\binom N2p^2q\Bigr|\le Cd_*\qquad\text{and}\qquad\Bigl|\frac{\Var X}{\tau_d^2}-1\Bigr|\le\frac C{d_*}
\]
for all $N$ and $1\le d\le N-2$ with $Nd$ even.
\item \leanname{TriangleMoments} (\leanname{triangleMoments}): for every $k$ and every $\eps>0$ there is a number $D_0$ such that, whenever $d_*\ge D_0$ and $Nd$ is even, the $k$th moment of $(X-\E X)/\tau_d$ is within $\eps$ of $(k-1)!!$ for even $k$, and of $0$ for odd $k$.
\item \leanname{TriangleLaw} (\leanname{triangleLaw}): for every real $t$ and every $\eps>0$ there is a number $D_0$ such that, whenever $d_*\ge D_0$ and $Nd$ is even, $\PP\bigl((X-\E X)/\tau_d\le t\bigr)$ is within $\eps$ of the distribution function of $\normal$ at $t$.
\end{itemize}
\par}
Together the last four statements are Theorem~\ref{thm:tri}. The first two of them hold for all degrees and not only when $d_*\to\infty$. In the last two the threshold depends only on $k$ or $t$ and on $\eps$; this is equivalent to convergence along every sequence with $d_*\to\infty$. Nothing is said about the size of the constants, and the convergence of the distribution functions is stated for each $t$ separately. \leanaxioms{} \leanaudit

\subsection{Differences between the two proofs}
The formal proof has the same plan as Sections~\ref{sec:moments} and~\ref{sec:triangles}, and it uses parts of the development which accompanies \cite{OF}: the identities \eqref{eq:pend}, \eqref{eq:free} and \eqref{eq:switch}, a crude bound like Lemma~\ref{lem:crude}, and the norm bound of Lemma~\ref{lem:hoeffding}. It differs from the text in the following points.
\begin{itemize}
\item \emph{Components.} The proof does not follow the components of $H$. It uses labellings of the vertices which are constant on every edge of $H$, and the sums $\sum_i\lceil|H_i|/2\rceil$ over the classes $H_i$ of edges with the same label. The rules of Lemma~\ref{lem:rules} are easy to check for such sums. The labelling by components gives $\s(H)$.
\item \emph{Constants.} The crude bound and the norm bound are proved with constants different from those of Lemmas~\ref{lem:crude} and~\ref{lem:hoeffding}.
\item \emph{The identity of Lemma~\ref{lem:XS}} is obtained from the trace of $A^3$, where $A=V+p(\J-I)$.
\item \emph{The moments of $S$.} Instead of isomorphism types of $k$-tuples, the formal proof sums over the multiplicities of the triangles, with multinomial coefficients, and compares the number of vertices of their union with $3k$ and the exponent. This gives Proposition~\ref{prop:Smoments} for $k\ge1$ with the exponent $\lfloor(3k-1)/2\rfloor$ in place of $(3k-1)/2$, so that $k=1$ and $k=2$ need no separate treatment.
\item \emph{The limit law.} Mathlib does not seem to contain the method of moments. It is replaced by Taylor's formula for the characteristic function, with a remainder bounded by an even moment, and L\'evy's continuity theorem.
\end{itemize}

\subsection{What is not verified}\label{ss:notverified}
The following has been proved on paper only:
\begin{itemize}
\item Theorems~\ref{thm:pm} and~\ref{thm:trees} and Proposition~\ref{prop:codegree}, that is, everything in Sections~\ref{sec:counts} to~\ref{sec:codegree};
\item Lemmas~\ref{lem:crude} and~\ref{lem:hoeffding} with the constants stated there; the second is used in this form in Lemma~\ref{lem:densebound};
\item in Section~\ref{sec:moments}, Lemma~\ref{lem:norm} in the form given there (see below for even $N$), and the formulas \eqref{eq:two} for two edges;
\item in Section~\ref{sec:triangles}, the bounds \eqref{eq:S4} as they are stated, and Remark~\ref{rem:odd}.
\end{itemize}
The numerical results of Section~\ref{sec:numerics} and the account of earlier work are not verified either.

\subsection{Imported statements}
Some of the statements that we import, or that we have modified, have been verified in Lean~4 in the development which accompanies \cite{OF}, in the folder \leanname{one-factorizations/lean} of the same repository. All of them are for even $N$. We list them, with the names of the formal statements in the namespace \leanname{OneFactorizations}; we have compared the statements by reading and have not compiled the code again.
{\sloppy
\begin{itemize}
\raggedright
\item \emph{Lemma~7.1 of \cite{OF}}, used here as (M1): \leanname{MeanBound.rookDisc2}, \leanname{MeanBound.zeroFreeDisc2_of_rook} and \leanname{MeanBound.zeroFreeAt2_of_disc}. They give the disc without zeros under the hypothesis $\|B\|_{\op}\le2d^{-1/3}$, for $b\le d\le N-1$, and the approximation of $\log W_G(1)$ by a Taylor polynomial of bounded degree with the error $O(N^{-4})$. The exponent of the radius and the degree of the polynomial are not the numbers printed in \cite{OF}, which has no influence here.
\item \emph{Lemma~7.6 of \cite{OF}}, used here as (M3): \leanname{Cumulants.templates}, for $b\le d\le N-1$.
\item \emph{Lemmas~9.2 and~9.3 of \cite{OF}}: \leanname{MeanBound.match_prob} and \leanname{MeanBound.new_moment}. We use the second one in part (c) of the proof of Proposition~\ref{prop:alpha}.
\item \emph{The weaker form of Proposition~\ref{prop:moments}}, with the exponent $\lceil|H|/2\rceil$: \leanname{CentredMoments.moment_count}, for $1\le d\le N-2$, with $p$ and $d$ in place of $p_*$ and $d_*$. It is superseded by the result above.
\item \emph{Lemma~\ref{lem:norm}} for even $N$ and $d\ge b-1$: \leanname{MeanBound.normTail}.
\end{itemize}
\par}
The following imported statements have not been verified formally in the form in which we use them: (M2), that is Lemma~7.5 of \cite{OF}, which gives the expansion in terms of $\homm(F,B)$, and the theorems of Gao \cite{GaoPM}, which are used for $d<N^{1/200}$ and, for the variance, for $d=O(N^{1/7}/\log N)$. We have read the statements of these theorems in arXiv version~2 and have not checked their proofs. The Poisson law of \cite{Bol,Wor}, used in Proposition~\ref{prop:codegree} for $\delta\ge3$, has not been verified formally either, and we have not read its original proofs.

\subsection{Dependencies}
The results depend on the following.
\begin{itemize}
\item Proposition~\ref{prop:moments} and Theorems~\ref{thm:tri} and~\ref{thm:trees} depend on nothing but the present text and standard facts.
\item Theorem~\ref{thm:pm} depends in addition on Lemmas~7.1 and~7.5 of \cite{OF} for $d\ge4(N\log N)^{3/4}$; on Lemmas~7.1, 7.5, 7.6 and~9.3 of \cite{OF} for $N^{1/200}\le d<4(N\log N)^{3/4}$; and on Theorems~1 and~10 of \cite{GaoPM} for smaller $d$ and for the variance when $d=O(N^{1/7}/\log N)$.
\item Proposition~\ref{prop:codegree} depends on the Poisson law of the number of triangles for fixed degree \cite{Bol,Wor} if $\delta\ge3$, and, for perfect matchings only, on Lemmas~7.1 and~7.5 of \cite{OF}.
\end{itemize}
The preprint \cite{OF} has not been refereed.

%% file: sections/declaration.tex
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The ideas, the proofs and the text are due to Claude Opus~5.6 (Anthropic), used through Claude Code. A first version of the proofs, in the form of a note, was checked by a separate AI agent, which found no error in them and proposed the extension of the variance asymptotics to degrees $d\ge C(N\log N)^{3/4}$; the proofs were then written again in full for the present text. Proposition~\ref{prop:codegree} was added at that stage. A complete draft of the present text was then checked by another AI agent, which worked through the proofs again and found no error in them, but found an error term of \cite{GaoPM} that had been copied incorrectly, and asked for a more complete account of a remark in \cite{GaoPM}. These points have been corrected, after a comparison with the arXiv version of \cite{GaoPM}. The corrected passages, including the case $\delta=2$ of Proposition~\ref{prop:codegree}, were then checked by the same agent, which found no error in them. \leandeclaration{} The earlier article \cite{OF}, from which several statements are used, was also produced with the help of AI systems and contains its own declaration. The author directed the work. No independent expert has reviewed the paper.